\documentclass[11pt]{amsart}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{conjecture}{Conjecture}[section]

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Dist}{Dist}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\Int}{Int}
\DeclareMathOperator{\filt}{filt}
\DeclareMathOperator{\infl}{infl}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\id}{id}
\newcommand{\Ver}{\mathrm{Ver}}
\newcommand{\St}{\mathrm{St}}
\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}

\newcommand{\cK}{\mathcal K}
\newcommand{\cT}{\mathcal T}

\newcommand{\cN}{\mathcal N}
\newcommand{\sU}{\mathbb U}
\newcommand{\sH}{\mathsf H}
\newcommand{\bbF}{\mathbb F}
\newcommand{\bbZ}{\mathbb Z}

\newcommand{\bbG}{\mathbb G}
\newcommand{\one}{\mathbf 1}

\newcommand{\shift}[1]{\langle #1\rangle}
\newcommand{\cE}{E}
\newcommand{\bZ}{\mathbb Z}
\newcommand{\bG}{\mathbb G}
\newcommand{\half}{\frac{1}{2}}

\begin{document}

\title[Cohomology rings of higher Verlinde categories]{Cohomology rings of higher Verlinde categories $\Ver_{p^n}$}

\renewcommand{\subjclassname}{\textup{2020} Mathematics Subject Classification}

\begin{abstract}
Let $k$ be an algebraically closed field of characteristic $p>0$ and let $\Ver_{p^n}$ be the symmetric tensor category of Benson, Etingof and Ostrik, the abelian envelope of the quotient of the category of tilting modules of $SL_2(k)$ by the thick ideal generated by the $n$-th Steinberg module. Benson and Etingof conjectured that the graded commutative algebra $\Ext^\bullet_{\Ver_{p^{n+1}}}(\one,\one)$ is isomorphic to an explicit algebra $E_n(p)$, the part of integer degree of a $\bbZ[\tfrac1p]$-graded polynomial algebra for $p=2$ and of a $\bbZ[\tfrac1p]$-graded polynomial algebra tensored with an exterior algebra for odd $p$, and that the inclusions $\Ver_{p^n}\subset\Ver_{p^{n+1}}$ induce the inclusions $E_{n-1}(p)\to E_n(p)$. We prove both statements for every prime $p$ and every $n\ge 0$, by realising $\Ver_{p^n}$ as the heart of a $t$-structure on the localisation of the stable category of graded modules over the $n$-th Frobenius kernel of the additive group at its top periodicity class, where extension groups become graded morphism groups.
\end{abstract}

\maketitle

\section*{Introduction to the AI proof}

\begin{center}\textsc{by David Benson and Pavel Etingof}\end{center}

This paper is an AI generated proof by Claude, of a conjecture we made
in~\cite{BE} about the cohomology of the Verlinde
 categories $\Ver_{p^n}$ constructed
in~\cite{BE18,BEO,Cou21}. These
form an ascending chain of finite incompressible symmetric tensor categories in
characteristic $p$. It is known, thanks to the recent AI generated 
work~\cite{CEFNO}
submitted to Hexagon by 
Coulembier, Etingof, Flake, Newton and Ostrik, that every symmetric tensor category of moderate
growth in characteristic $p$ fibres over the union, $\Ver_{p^\infty}$ of these ones. This
is the prime characteristic analogue of a theorem of Deligne~\cite{Del02}.

In the paper~\cite{BE}, we constructed explicit algebras $\cE_n(p)$, and
conjectured that 
\[ \Ext^*_{\Ver_{p^{n}}}(k,k)\cong\cE_{n-1}(p). \] 
The first comment to make is that this statement makes no mention of
the tensor structure of $\Ver_{p^n}$, so we only need to think of it
as the abelian category of finitely generated modules for the ring of
endomorphisms of a certain direct sum of tilting 
modules for $SL_2$.

Let us begin with the case $p=2$; the odd
prime case is similar, but with a slight added complication that
doesn't change the underlying idea or the strategy.
To describe the algebras $\cE_n(2)$, if $R$ is a $\bZ[\half]$-graded ring,
we define $\Int(R)$ to be the $\bZ$-graded subalgebra
$\bigoplus_{m\in\bZ}R_m$.
Let $R(n,2)=k[x_1,\dots,x_n]$ be the $\bZ[\half]$-graded polynomial
algebra with generators $x_i$ in degrees $|x_i|=1-\frac{1}{2^i}$, and
let $\cE_n(2)=\Int(R(n,2))$. 

The problem with proving such a conjecture is that it is hard to see
where an algebra such as $\cE_n(2)$ might come from. This failure of
imagination was a large part of the obstruction to finding a proof. What Claude
did was to find a perfectly natural construction that produces such a
ring, and explain why it is related to the Verlinde categories. 

The idea is to produce a $\bZ^2$-graded polynomial ring, with one
generator inverted, whose degree
$(*,0)$ part is $\cE_{n-1}(2)$, thereby avoiding invoking
$\bZ[\half]$-gradings. The generators are $\lambda_1,\dots,\lambda_n$ with  
$|\lambda_i|=(1,2^i)$, and we invert $\lambda_n$ to get
$R'(n,2)=k[\lambda_1,\dots,\lambda_n,\lambda_n^{-1}]$. For $1\le i\le n-1$, we set 
\[ x_i=\lambda_{n-i}\,\lambda_n^{-\frac{1}{2^{i}}} \]
as elements of
$k[\lambda_1,\dots,\lambda_n,\lambda_n^{-\frac{1}{2^n}}]\supseteq
R'(n,2)$ of degree $(1-\frac{1}{2^i},0)$. 
It is not hard to see that 
\[ R'(n,2)^{*,0}\cong\Int(R(n-1,2))=\cE_{n-1}(2). \] 
So for example, if $n=3$ then $|\lambda_1|=(1,2)$, $|\lambda_2|=(1,4)$,
$|\lambda_3|=(1,8)$, and
$R'(3,2)^{*,0}\cong\cE_2(2)$ is generated by 
$x_1^2=\lambda_2^2\lambda_3^{-1}$ of degree one, 
$x_1x_2^2=\lambda_1^2\lambda_2\lambda_3^{-1}$ of degree two, 
and $x_2^4=\lambda_1^4\lambda_3^{-1}$ of degree three.

When $p$ is odd, the situation is similar, except that there are both
polynomial and exterior generators, as one might expect. So the
algebra 
\[ R(n,p)=k[x_1,\dots,x_n]\otimes\Lambda(\xi_1,\dots,\xi_n) \] 
is the $\bZ[\frac{1}{p}]$-graded polynomial tensor exterior algebra with
polynomial generators $x_i$ in degrees $|x_i|=\frac{2(p^i-1)}{p^i}$
and exterior generators $|\xi_i|=|x_i|-1=\frac{p^i-2}{p^i}$, and with
$\cE_{n}(p)=\Int(R(n,p))$. The $\bZ^2$-graded algebra is
\[ R'(n,p)=k[x'_1,\dots,x'_n,{x'_n}^{-1}]\otimes\Lambda(\lambda_1,\dots,\lambda_{n}) \]
with $|x'_i|=(2,2p^i)$ and $|\lambda_i|=(1,2p^{i-1})$. For $1\le i\le
n-1$ we set
\begin{align*}
x_i=x'_{n-i}{x'_n}^{-\frac{1}{p^i}}, \qquad
\xi_i=\lambda_{n+1-i}{x'_n}^{-\frac{1}{p^i}}.
\end{align*}
as elements of
\[ k[x'_1,\dots,x'_n,{x'_n}^{-\frac{1}{p^n}}]\otimes\Lambda(\lambda_1,\dots,\lambda_{n}) 
\supseteq R'(n,p) \]
of degrees $|x_i|=(2-\frac{2}{p^i},0)$ and
$|\xi_i|=(1-\frac{2}{p^i},0)$. Then we have
\[ R'(n,p)^{*,0}\cong \Int(R(n-1,p))\cong \cE_{n-1}(p). \]
The disappearance of $\lambda_1$ in this process is due to the fact that no element of $R'(n,p)$
involving it can have second degree zero. This leaves just $n-1$
exterior generators for $R(n-1,p)$, as required.

The interpretation for the $\bZ^2$-graded algebra $R'(n,p)$, both for
$p=2$ and $p$ odd, is as follows. Let $T\subseteq SL_2(k)$ be the
subgroup scheme of
diagonal matrices, isomorphic to $\bG_m$. Let $U\subseteq SL_2(k)$ be
the subgroup scheme of lower unitriangular matrices, isomorphic to $\bG_a$, so that the
Borel subgroup of lower triangular matrices is $U\rtimes T$. Let $U_n$
be the $n$th Frobenius kernel of $U$, and let $D_n$ be its
distribution algebra (the dual Hopf algebra) so that finite
dimensional $U_n\rtimes T$-modules are the same as $D_n$-modules
$\bZ$-graded by weights for $T$. This makes the Ext groups doubly
graded by degree and weight. We have
\[ \bigoplus_{i,j}\Ext^{i,j}_{D_n}(k,k)\cong 
\begin{cases} k[\lambda_1,\dots,\lambda_n] & p=2 \\
k[x'_1,\dots,x'_n] \otimes \Lambda(\lambda_1,\dots,\lambda_n) 
& p \text{ odd.} \end{cases} \]
as doubly graded rings.
It follows that in order to prove the conjecture, it suffices to show
that there is a categorical interpretation of inverting $\lambda_n$
($p=2$), $x'_n$ ($p$ odd)
on the stable category of graded $D_n$-modules 
to give a triangulated category with a heart equivalent to $\Ver_{p^n}$.
This is the core of the proof, occupying most of the paper. 
Then comparing $\Ver_{p^{n}}$ with $\Ver_{p^{n+1}}$
involves analysing the Frobenius morphism on tilting modules, and is
relatively straightforward.

\section{Introduction}

\subsection{The conjecture and the main result}

Throughout, $k$ is an algebraically closed field of characteristic $p>0$. Let $G=SL_2$ over $k$, let $\cT_p$ be the category of finite-dimensional tilting $G$-modules, with indecomposable objects $T_m$ ($m\ge 0$) of highest weight $m$, and let $\St_r=T_{p^r-1}=L(p^r-1)$ be the $r$-th Steinberg module. For $n\ge 1$ Benson, Etingof and Ostrik \cite{BEO} consider the thick tensor ideal $\cI_n\subset\cT_p$ generated by $\St_n$, which consists of the direct sums of the $T_m$ with $m\ge p^n-1$, and the quotient $\cT_{n,p}=\cT_p/\cI_n$. They prove that $\cT_{n,p}$ has an abelian envelope, a finite symmetric tensor category
\[
\Ver_{p^n}=\Ver_{p^n}(k)\;:=\;\cC(\cT_{n,p}),
\]
containing $\cT_{n,p}$ as a full rigid monoidal subcategory, with $(p-1)p^{n-1}$ simple objects, and that there are inclusions of tensor categories $\Ver_{p^n}\subset\Ver_{p^{n+1}}$ \cite[Theorems 4.2 and 4.34]{BEO}.
 We write $F\colon\cT_p\to\cT_{n,p}\hookrightarrow\Ver_{p^n}$ for the resulting symmetric monoidal functor and $\one=F(T_0)$ for the unit object. For $n=1$, $\Ver_p$ is the semisimple Verlinde category; for $p=2$, $\Ver_{2^n}$ is the category $\cC_{2n-2}$ of \cite{BE18}.

Benson and Etingof \cite{BE} proved that $\Ext^\bullet_{\Ver_{p^n}}(\one,\one)$ is a finitely generated graded commutative $k$-algebra, computed it in several cases by machine, and conjectured its structure in general. We recall their definitions \cite[Sections 2 and 3]{BE}. An element $r$ of $\bbZ[\frac1p]$ is called even if $r/2\in\bbZ[\frac1p]$ and odd otherwise; so for $p=2$ every element is even. A $\bbZ[\frac1p]$-graded $k$-algebra $R$ is graded commutative if $yx=(-1)^{|x||y|}xy$ for homogeneous $x,y$, where $(-1)^a$ means $+1$ for $a$ even and $-1$ for $a$ odd. For such an algebra, $\Int(R)$ denotes the $\bbZ$-graded algebra $\bigoplus_{m\in\bbZ}R_m$.

\begin{definition}[Benson--Etingof {\cite[Definitions 3.1 and 3.4]{BE}}]\label{def:E}
Let $n\ge 0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $p=2$, let $R(n,2)=k[x_1,\dots,x_n]$ be the $\bbZ[\frac12]$-graded polynomial algebra with $|x_i|=1-2^{-i}$, and let $E_n(2)=\Int(R(n,2))$.
\item For $p$ odd, let $R(n,p)=k[x_1,\dots,x_n]\otimes\Lambda(\xi_1,\dots,\xi_n)$ be the $\bbZ[\frac1p]$-graded commutative algebra with $|x_i|=2-2p^{-i}$ (even) and $|\xi_i|=1-2p^{-i}$ (odd), and let $E_n(p)=\Int(R(n,p))$.
\end{enumerate}
For every $p$ there is an inclusion of graded algebras $E_{n-1}(p)\to E_n(p)$ sending each generator $x_i$, respectively $\xi_i$, of $R(n-1,p)$ to the generator of the same name in $R(n,p)$.
\end{definition}

For $p=2$ the inclusion $E_{n-1}(2)\to E_n(2)$ is the one named in \cite[Section 3.1]{BE}. For odd $p$, \cite{BE} speak of ``natural inclusion maps $E_{n-1}(p)\to E_n(p)$'' without writing a formula; we take them to be the maps just described, which are the restrictions to integer degrees of the inclusions $R(n-1,p)\subset R(n,p)$ of $\bbZ[\tfrac1p]$-graded algebras. The second statement of Theorem~B below is formulated so as not to depend on this reading.

\begin{conjecture}[Benson--Etingof {\cite[Conjecture 1.3]{BE}}]\label{conj}
The graded commutative $k$-algebra $\Ext^\bullet_{\Ver_{p^{n+1}}}(\one,\one)$ is isomorphic to $E_n(p)$, and the inclusion $\Ver_{p^n}\subset\Ver_{p^{n+1}}$ induces the inclusion $E_{n-1}(p)\to E_n(p)$.
\end{conjecture}

The main result of this paper is a proof of this conjecture. We index by the category rather than by the algebra, so that $\Ver_{p^n}$ is paired with $E_{n-1}(p)$.

\begin{theoremA}
For every prime $p$ and every $n\ge 1$ there is an isomorphism of graded $k$-algebras
\[
\Ext^\bullet_{\Ver_{p^n}}(\one,\one)\;\cong\;E_{n-1}(p).
\]
\end{theoremA}

\begin{theoremB}
The isomorphisms of Theorem A can be chosen for all $n\ge 1$ simultaneously so that, for every $n$, the homomorphism
\[
\Ext^\bullet_{\Ver_{p^n}}(\one,\one)\longrightarrow \Ext^\bullet_{\Ver_{p^{n+1}}}(\one,\one)
\]
induced by the inclusion $\sH\colon\Ver_{p^n}\hookrightarrow\Ver_{p^{n+1}}$ of \cite[Theorem 4.34]{BEO} is the homomorphism $E_{n-1}(p)\to E_n(p)$ of Definition~\ref{def:E}. In particular this homomorphism is injective, and it is the restriction to integer degrees of the inclusion $R(n-1,p)\subset R(n,p)$ of $\bbZ[\tfrac1p]$-graded algebras.
\end{theoremB}

Theorem A is proved in Section~\ref{sec:ring} (Theorem~\ref{thm:A}) and Theorem B in Section~\ref{sec:frobenius} (Theorem~\ref{thm:B}). Along the way we obtain a description of $\Ver_{p^n}$ itself, Theorem~\ref{thm:tensor-equivalence}, and of all its extension groups, Corollary~\ref{cor:ext-hom}, which we now explain.

\subsection{The picture}\label{sec:picture}

Let $T\subset G$ be the diagonal torus, let $U\cong\bbG_a$ be the lower unitriangular subgroup, and let $U_n$ be the $n$-th Frobenius kernel of $U$. The distribution algebra of $U_n$ is
\[
D_n=\Dist(U_n)=k[y_0,\dots,y_{n-1}]/(y_0^p,\dots,y_{n-1}^p),\qquad y_j=f^{(p^j)},
\]
where $f^{(a)}$ are the divided powers of the lower root vector $f$, and $y_j$ has weight $-2p^j$ for the adjoint action of $T$. A finite-dimensional $U_n\rtimes T$-module is the same as a finite-dimensional $\bbZ$-graded $D_n$-module, the grading being by $T$-weights. The cohomology algebra $H^\bullet(U_n,k)$ is a polynomial algebra tensored with an exterior algebra (a polynomial algebra when $p=2$), and $T$ acts on it; its generators carry weights that are powers of $p$ times $2$ (Lemma~\ref{lem:cohomology-ring}). Let $z$ be the generator of highest weight: the polynomial generator coming from the top factor $k[y_{n-1}]/(y_{n-1}^p)$, of degree $\delta=2$ and weight $\chi=2p^n$ when $p$ is odd, and of degree $\delta=1$ and weight $\chi=2^n$ when $p=2$.

Let $\cC_n$ be the stable category of finite-dimensional $U_n\rtimes T$-modules. Because the grading is present, multiplication by $z$ is not an endomorphism of the identity functor but a natural morphism $N\to\Sigma^\delta(N\otimes k_{-\chi})$, where $k_\mu$ is the one-dimensional module of weight $\mu$. Inverting it is the passage to a Verdier quotient $\cK_n$ of $\cC_n$ by a thick tensor ideal, in which the graded morphism groups are
\[
\Hom^d_{\cK_n}(M,N)=\Big(H^\bullet(U_n,M^*\otimes N)[z^{-1}]\Big)_{\text{degree }d,\ \text{weight }0}
\]
(Proposition~\ref{prop:localised-hom}). The simple $G$-modules $L(i)$ with $0\le i<(p-1)p^{n-1}$, those whose top $p$-adic digit is at most $p-2$, restrict to objects of $\cK_n$ that admit no morphisms of negative degree between them and only scalar morphisms in degree zero (Proposition~\ref{prop:first-count}). Hence they are the simple objects of the heart $\cH_n$ of a bounded $t$-structure on the triangulated subcategory they generate. The tilting modules $T_m$ with $p^{n-1}-1\le m\le p^n-2$ restrict to projective objects of $\cH_n$ whose morphisms in $\cK_n$ are exactly their $G$-homomorphisms (Propositions~\ref{prop:second-count} and \ref{prop:end-algebra}), and their sum is a projective generator (Proposition~\ref{prop:projective-generator}). Since these $T_m$ are the splitting objects of $\cT_{n,p}$ and the images $F(T_m)$ are the indecomposable projectives of $\Ver_{p^n}$, Morita theory identifies $\cH_n$ with $\Ver_{p^n}$ as abelian categories, with $k$ corresponding to $\one$ (Theorem~\ref{thm:abelian-equivalence}). Extension groups in a heart with such a projective generator are graded morphism groups of the ambient triangulated category (Lemma~\ref{lem:heart-ext}), so
\[
\Ext^\bullet_{\Ver_{p^n}}(\one,\one)\cong\Big(H^\bullet(U_n,k)[z^{-1}]\Big)_{\text{weight }0},
\]
and the right-hand side is $E_{n-1}(p)$: the fractional degrees in Definition~\ref{def:E} are the quantities $\deg(g)-\delta\wt(g)/\chi$ for the generators $g$ of $H^\bullet(U_n,k)$ (Proposition~\ref{prop:naming}). This proves Theorem A.

The heart $\cH_n$ is closed under the tensor product of $\cK_n$, and restriction of tilting modules is a faithful symmetric monoidal functor $\cT_{n,p}\to\cH_n$; the universal property of the abelian envelope then upgrades the abelian equivalence to an equivalence of symmetric tensor categories $\Ver_{p^n}\simeq\cH_n$ (Theorem~\ref{thm:tensor-equivalence}). Pull-back along the Frobenius morphism $U_{n+1}\rtimes T\to U_n\rtimes T$ induces an exact symmetric monoidal functor $\cK_n\to\cK_{n+1}$ which maps $\cH_n$ into $\cH_{n+1}$, sends $L(i)$ to $L(pi)$, and acts on cohomology by inflation, raising the index of every generator by one. Comparing its value on the generating object with that of the inclusion $\sH$ of \cite{BEO}, and using the universal properties of $\cT_p$ and of the abelian envelope, we show that it is isomorphic to $\sH$ (Proposition~\ref{prop:recognise-H}). Theorem B follows.

\subsection{Relation to the literature}\label{sec:literature}

The relation between $\Ver_{p^n}$ and stable module categories goes back to Benson and Etingof \cite[Section 4.4]{BE18}, who showed that restriction to the finite group $SL_2(\bbF_q)$, $q=p^n$, identifies $\cT_{n,p}$ with a stable category of modules, and that restriction to $U(\bbF_q)\cong(\bbZ/p)^n$ is still a bijection on isomorphism classes. Coulembier and Flake \cite{CF24} construct $\Ver_{p^n}$ from the representation categories of elementary abelian $p$-groups, and in \cite{CF25} they study the tensor ideal generated by the restriction of a Steinberg module to such a group. Baine, Fell, Romanov, Sherman and Williamson \cite{BFRSW} introduce a tensor functor on the modular representations of a reductive group which, for $SL_2$, is restriction to the first Frobenius kernel of the unipotent radical with the torus followed by the passage to a stable category; at the first level $n=1$ the periodicity becomes a twist of the grading there as it does here. Newton \cite[Theorems 2 and 5.12]{N} proved that the abelian category underlying $\Ver_{p^n}$ is a Serre quotient $\mathcal A_n/\mathcal B_n$ of the category of $SL_2$-modules with weights less than $p^n-1$ by the Serre subcategory generated by the $L(i)$ with $(p-1)p^{n-1}\le i<p^n-1$, the equivalence being given by $\Hom_{SL_2}(Q,-)$ for the same module $Q=\bigoplus_{m=p^{n-1}-1}^{p^n-2}T_m$ used here, and that the inclusion $\Ver_{p^n}\subset\Ver_{p^{n+1}}$ is induced by the Frobenius twist of representations \cite[Proposition 4.2]{N}; his model of the abelian category is not monoidal \cite[Remark 5.9]{N}, and he computes no extension groups. That modules of a Frobenius kernel form the abelian envelope of the image of tilting modules is noted in \cite[Section 2.10, Example 4]{BEO}.

What is added here is the realisation of $\Ver_{p^n}$ inside a triangulated category, with its tensor structure: the localisation of the graded stable category of the $n$-th Frobenius kernel at the top periodicity class, the $t$-structure on it whose heart is $\Ver_{p^n}$ as a symmetric tensor category, the resulting identification of all extension groups of $\Ver_{p^n}$ with graded morphisms, the computation of the ring for all $p$ and $n$, and the identification of the maps induced by the inclusions. For $p=2$ the rings of $\Ver_4$ and $\Ver_8$ were computed in \cite[Section 5.2]{BE18}, and \cite{BE} report machine verifications of Conjecture~\ref{conj} in a range of degrees for $p=2$, $n\le 4$, for $p=3$, $n\le 3$, and for $p=5$, $n=2$ (in their indexing).

\subsection{Inputs from the literature}\label{sec:inputs}

The following results are used without proof; each is cited where it is used.
\begin{enumerate}[label=\textup{(I\arabic*)},leftmargin=*]
\item\label{I:steinberg} Steinberg's tensor product theorem: for $0\le i<p^n$ with $p$-adic digits $i=\sum_{j<n}i_jp^j$, $0\le i_j\le p-1$, one has $L(i)\cong\bigotimes_j L(i_j)^{(j)}$, where $(\cdot)^{(j)}$ is the $j$-fold Frobenius twist \cite[II.3.17]{Jan03}.
\item\label{I:tilting} Tilting modules of $SL_2$ \cite[Proposition 3.1 and Lemma 3.10]{BEO}, \cite{Don93}, \cite[II.E.1, II.E.9]{Jan03}: for $0\le a\le p-1$, $T_a=L(a)=\nabla(a)=\Delta(a)$; for $p\le a\le 2p-2$, $T_a$ has a Weyl filtration with factors $\Delta(a)$ and $\Delta(2p-2-a)$, hence by self-duality a good filtration with factors $\nabla(a)$ and $\nabla(2p-2-a)$; and Donkin's tensor product formula $T_{a+pb}\cong T_a\otimes T_b^{(1)}$ holds for $p-1\le a\le 2p-2$ and $b\ge 0$. Tilting modules are self-dual, and tensor products of tilting modules are tilting.
\item\label{I:steinberg-proj} The Steinberg module $\St_r$ is projective and injective as a module over the Frobenius kernel $G_r$ \cite[II.10]{Jan03}.
\item\label{I:lhs} For a normal subgroup scheme $N$ of a finite group scheme $\Gamma$ and a $\Gamma$-module $M$ that is injective over $N$, inflation $H^\bullet(\Gamma/N,M^N)\to H^\bullet(\Gamma,M)$ is an isomorphism, compatible with cup products by classes inflated from $\Gamma/N$; this is the degenerate case of the Lyndon--Hochschild--Serre spectral sequence \cite[I.6.6]{Jan03}. For a normal Hopf subalgebra $A\subset B$ of finite-dimensional Hopf algebras and a $B$-module $Y$, the tensor identity $(B\otimes_Ak)\otimes Y\cong B\otimes_A(Y|_A)$ holds naturally in $Y$.
\item\label{I:BEO} From \cite{BEO}. The category $\Ver_{p^n}$ is defined as $\cC(\cT_{n,p})$, where for a Karoubian rigid monoidal category $\cT$ with finitely many indecomposable splitting objects $P_1,\dots,P_r$ the category $\cC(\cT)$ is the category of finite-dimensional modules over $\End_\cT(P_1\oplus\cdots\oplus P_r)^{\mathrm{op}}$, with the functor $F\colon\cT\to\cC(\cT)$ given on the splitting ideal by $Q\mapsto\bigoplus_i\Hom_\cT(P_i,Q)$; its image is the ideal of projective objects of $\cC(\cT)$, and $F(P_i)$ is the projective cover of the $i$-th simple object (Section 2.4 and Proposition 2.24). The splitting objects of $\cT_{n,p}$ are the direct sums of the $T_m$ with $p^{n-1}-1\le m\le p^n-2$ (Proposition 3.9), $\cT_{n,p}$ is separated (Corollary 3.8), the functor $\cT_{<p^n-1}\to\cT_{n,p}$ is an equivalence of additive categories (Proposition 3.5), $L(i)\otimes\St_{n-1}$ is tilting for $i\le p^n-1$ (Lemma 3.3), and $\Hom_G(k,T_s)\ne 0$ only for $s=2p^l-2$ (Lemma 3.6). The functor $F\colon\cT_{n,p}\to\Ver_{p^n}$ is fully faithful and $\Ver_{p^n}$ is the abelian envelope of $\cT_{n,p}$ (Theorem 4.2): for every multitensor category $\cD$, restriction along $F$ is an equivalence between tensor functors $\Ver_{p^n}\to\cD$ and faithful monoidal functors $\cT_{n,p}\to\cD$, and likewise for symmetric categories and symmetric functors; the version for categories without braiding is asserted in the proof of Theorem 2.42(ii), with reference to \cite[Theorem 9.2.1]{EHS}. For a Karoubian monoidal category $\cC$ over $k$, the category of monoidal functors $\cT_p\to\cC$ is equivalent, via evaluation at $T_1$, to the category of Temperley--Lieb objects of $\cC$ (Proposition 3.21, after Ostrik \cite{O}; here $\cT_p$ is identified with the Temperley--Lieb category). Finally, the inclusion $\sH\colon\Ver_{p^{n}}\to\Ver_{p^{n+1}}$ (Theorem 4.34, in the indexing of the present paper) is the extension to the abelian envelope of the composite of $F$ with the Frobenius functor of \cite{EO}; it is a tensor functor, and for $p^n>2$ one has $\sH(F(T_1))\cong\sU$, where $\sU$ is the simple middle composition factor of $F(T_p)\in\Ver_{p^{n+1}}$, whose composition series is $[F(T_{p-2}),\sU,F(T_{p-2})]$ (Lemma 4.30 and Corollary 4.32; the hypothesis $p^n>2$ is where the Frobenius--Perron dimension $2\cos(\pi/p^n)$ of $\sU$ computed in the proof of Lemma 4.30 is nonzero).

\item\label{I:textbook} Standard facts: the heart of a $t$-structure is abelian and its short exact sequences are the triangles with all three terms in the heart \cite{BBD}; Verdier quotients of triangulated categories by thick subcategories; the Künneth formula for $\Ext$ over a tensor product of finite-dimensional algebras; the stable category of a finite-dimensional Hopf algebra is a rigid tensor triangulated category; a tensor functor between tensor categories is by definition exact and monoidal, and it is automatically faithful \cite[Remark 4.3.10]{EGNO}.
\end{enumerate}

\subsection{Conventions}\label{sec:conventions}

All modules are finite-dimensional over $k$. ``Module'' for $U_n\rtimes T$ means a finite-dimensional $D_n$-module $M=\bigoplus_{\mu\in\bbZ}M_\mu$ with $y_jM_\mu\subset M_{\mu-2p^j}$; morphisms preserve weights. For a module $N$ and $\nu\in\bbZ$ we write $N\shift\nu=N\otimes k_\nu$, so that $(N\shift\nu)_\mu=N_{\mu-\nu}$. A homogeneous linear map $f\colon M\to N$ \emph{of weight} $\mu$ satisfies $f(M_\lambda)\subset N_{\lambda+\mu}$; it is the same as a weight-preserving map $M\to N\shift{-\mu}$. Accordingly $\Ext^d_{D_n}(M,N)$ is a $\bbZ$-graded vector space whose weight-$\mu$ part is $\Ext^d_{U_n\rtimes T}(M,N\shift{-\mu})$, and $H^d(U_n,N)=\Ext^d_{D_n}(k,N)$ with this grading. For $B=k[y]/(y^p)$ with $y$ of weight $-2s$ and $1\le a\le p$, $J_a(\mu)$ is the cyclic $B$-module of dimension $a$ generated in weight $\mu$; its weights are $\mu,\mu-2s,\dots,\mu-2(a-1)s$. In a triangulated category, $[1]$ or $\Sigma$ denotes the suspension and $\Hom^d(X,Y)=\Hom(X,Y[d])$. For a $G$-module $M$ we write $M|$ for its restriction to $U_n\rtimes T$ when the level $n$ is clear. Finally $q=p^{n-1}$ throughout Sections~\ref{sec:restriction} to \ref{sec:tensor}.

\section{Graded modules over the Frobenius kernels of the additive group}\label{sec:graded}

This section fixes the algebra $D_n$, its cohomology with torus weights, the stable category of graded modules, and the periodicity class $z$ that will be inverted.

\subsection{The algebra $D_n$ and its cohomology}

The algebra $D_n=\Dist(U_n)$ is a finite-dimensional commutative and cocommutative Hopf algebra, with coproduct 
$$
\Delta f^{(a)}=\sum_{b+c=a}f^{(b)}\otimes f^{(c)}.
$$ 
It is local, with one-dimensional socle spanned by $\prod_{j<n}y_j^{p-1}$, which has weight $-2(p^n-1)$. As an algebra, but not as a Hopf algebra,
\[
D_n=\bigotimes_{j<n}B_j,\qquad B_j=k[y_j]/(y_j^p),
\]
and $B_j$ is graded by giving $y_j$ the weight $-2p^j$. A graded $D_n$-module is projective if and only if it is injective, if and only if it is graded free; the tensor product of a graded free module with any module is graded free. The dual $M^*$ of a module has weights $-\mu$ for the weights $\mu$ of $M$.

\begin{lemma}\label{lem:one-factor-cohomology}
Let $B=k[y]/(y^p)$ with $y$ of weight $-2s$. Then $H^\bullet(B,k)=\Ext^\bullet_B(k,k)$ is $k[x]\otimes\Lambda(\lambda)$ if $p$ is odd and $k[\lambda]$ if $p=2$, where $\lambda\in H^1(B,k)$ has weight $2s$ and $x\in H^2(B,k)$ has weight $2ps$. For odd $p$ the class $x$ is the Yoneda class of the exact sequence
\begin{equation}\label{eq:periodic-odd}
0\to k_{-2ps}\to B\shift{-2s}\to B\to k\to 0,
\end{equation}
whose maps send $1\mapsto y^{p-1}$, $1\mapsto y$, $1\mapsto 1$; for $p=2$ the class $\lambda$ is the class of $0\to k_{-2s}\to B\to k\to 0$. Cup product with $x$ (respectively with $\lambda$ when $p=2$) is an isomorphism $H^i(B,M)\to H^{i+2}(B,M)$ (respectively $H^i(B,M)\to H^{i+1}(B,M)$) for every graded $B$-module $M$ and every $i\ge 1$.
\end{lemma}

\begin{proof}
The minimal graded free resolution of $k$ is periodic: $P_i=B\shift{\nu_i}$ with $\nu_{2a}=-2aps$ and $\nu_{2a+1}=-2aps-2s$, the differentials being alternately multiplication by $y$ and by $y^{p-1}$. Hence $H^i(B,k)$ is one-dimensional, of weight $-\nu_i$, in every degree $i\ge 0$. The multiplicative structure is classical (for odd $p$ the algebra is graded commutative, so the odd generator squares to zero and the even one is a polynomial generator; for $p=2$ the square of the degree-one class is the degree-two class). The last statement is the periodicity $\Omega^2k\cong k_{-2ps}$ (respectively $\Omega k\cong k_{-2s}$), since cup product with the Yoneda class of \eqref{eq:periodic-odd} is the composite of the connecting isomorphisms.
\end{proof}

\begin{lemma}\label{lem:cohomology-ring}
As graded algebras with $T$-action, $H^\bullet(U_n,k)=\bigotimes_{j<n}H^\bullet(B_j,k)$. Writing $\lambda_j$ and $x'_j$ ($1\le j\le n$) for the generators of the factor $B_{j-1}$, one has
\[
H^\bullet(U_n,k)=k[x'_1,\dots,x'_n]\otimes\Lambda(\lambda_1,\dots,\lambda_n)\ \ (p\text{ odd}),\qquad H^\bullet(U_n,k)=k[\lambda_1,\dots,\lambda_n]\ \ (p=2),
\]
with $x'_j$ of degree $2$ and weight $2p^j$, and $\lambda_j$ of degree $1$ and weight $2p^{j-1}$.
\end{lemma}

\begin{proof}
The Yoneda algebra $\Ext^\bullet_{D_n}(k,k)$ depends only on the augmented algebra $D_n=\bigotimes_jB_j$, and the Künneth formula identifies it with the graded tensor product of the algebras $\Ext^\bullet_{B_j}(k,k)$, compatibly with weights. Apply Lemma~\ref{lem:one-factor-cohomology} with $s=p^{j-1}$ to the factor $B_{j-1}$.
\end{proof}

\begin{definition}\label{def:z}
Put $(\delta,\chi)=(2,2p^n)$ if $p$ is odd and $(\delta,\chi)=(1,2^n)$ if $p=2$. Let $z\in H^\delta(U_n,k)_\chi$ be the generator of the top factor: $z=x'_n$ for $p$ odd and $z=\lambda_n$ for $p=2$. It spans the weight-$\chi$ part of $H^\delta(U_n,k)$, and it is the Yoneda class of the exact sequence of $U_n\rtimes T$-modules obtained by inflating the sequence of Lemma~\ref{lem:one-factor-cohomology} for $B=B_{n-1}$ along $U_n\to U_n/U_{n-1}$, whose distribution algebra is $B_{n-1}$ with $y_{n-1}$ primitive. We write $Z$ for this inflated exact sequence.
\end{definition}

\subsection{The stable category and the morphism $z$}

Let $\cC_n$ be the stable category of finite-dimensional $U_n\rtimes T$-modules: its objects are the modules and its morphisms are the weight-preserving module maps modulo those that factor through a graded free module. It is a rigid symmetric tensor triangulated category with suspension $\Sigma=\Omega^{-1}$, and
\begin{equation}\label{eq:stable-hom}
\Hom_{\cC_n}(M,\Sigma^dN)=\widehat{\Ext}^{\,d}_{U_n\rtimes T}(M,N)=\widehat H^{\,d}(U_n,M^*\otimes N)_0\qquad(d\in\bbZ),
\end{equation}
the weight-zero part of Tate cohomology, which for $d\ge 1$ is ordinary cohomology. A class in $H^d(U_n,k)_\mu$ is thus a morphism $k\to\Sigma^dk_{-\mu}$ of $\cC_n$. For a module $N$ and $c\in\bbZ$ put
\[
N(c)=\Sigma^{\delta c}\big(N\shift{-c\chi}\big).
\]
Then $z$ is a morphism $z\colon k\to k(1)$ in $\cC_n$, and for every module $N$ we have the morphism $z_N=z\otimes N\colon N\to N(1)$, natural in $N$. Composing with $z$ identifies $\Hom_{\cC_n}(M,\Sigma^dN(c))$ with the weight-$c\chi$ part of $\widehat H^{\,d+\delta c}(U_n,M^*\otimes N)$, and the transition maps $\Hom_{\cC_n}(M,\Sigma^dN(c))\to\Hom_{\cC_n}(M,\Sigma^dN(c+1))$ given by $z_{N(c)}$ are multiplication by $z$ in cohomology.

\section{Inverting the periodicity class}\label{sec:localisation}

We now invert $z$ on the whole stable category and compute the morphism groups of the result.

\subsection{The localised category}

Let $\cN_n\subset\cC_n$ be the full subcategory of objects $a$ such that $z^m_a\colon a\to a(m)$ is zero for some $m\ge 1$, where $z^m_a=z^{\otimes m}\otimes a$. By Lemma~\ref{lem:invert}(L2) in Appendix~\ref{app:invert}, $\cN_n$ is a thick tensor ideal of $\cC_n$, equal to the thick tensor ideal generated by the cone of $z$. Let
\[
\cK_n=\cC_n/\cN_n
\]
be the Verdier quotient. It is a rigid symmetric tensor triangulated category, and the quotient functor $\cC_n\to\cK_n$ is exact and symmetric monoidal. A module $N$ is zero in $\cK_n$ if and only if some power of $z$ annihilates the identity of $N$, that is $z^m\cdot\id_N=0$ in $\Ext^{\delta m}_{U_n\rtimes T}(N,N\shift{-m\chi})$.

\begin{proposition}\label{prop:localised-hom}
For modules $M,N$ and $d\in\bbZ$,
\[
\Hom_{\cK_n}(M,\Sigma^dN)=\varinjlim_c\Hom_{\cC_n}\big(M,\Sigma^dN(c)\big)=\varinjlim_c H^{\,d+\delta c}(U_n,M^*\otimes N)_{c\chi},
\]
the transition maps being multiplication by $z$; composition in $\cK_n$ is induced by the Yoneda product. In particular
\[
\Hom^d_{\cK_n}(k,k)=\Big(H^\bullet(U_n,k)[z^{-1}]\Big)_{\text{degree }d,\ \text{weight }0},
\]
where $z^{-1}$ has degree $-\delta$ and weight $-\chi$, and composition is the cup product.
\end{proposition}

\begin{proof}
This is Lemma~\ref{lem:invert} of Appendix~\ref{app:invert}, applied to the symmetric tensor triangulated category $\cC_n$, the invertible object $u=k(1)$ and the morphism $z\colon k\to u$. For fixed $d$ the degrees $d+\delta c$ are positive for large $c$, so only ordinary cohomology enters. For the last statement, $z$ is a non-zero-divisor of $H^\bullet(U_n,k)$ by Lemma~\ref{lem:cohomology-ring}, so the colimit is the weight-zero, degree-$d$ part of the localisation. Two remarks on signs. The identification of $\Hom_{\cC_n}(M,\Sigma^dN(c))$ with cohomology moves the suspension $\Sigma^{\delta c}$ past morphisms, which introduces no sign because $\delta c$ is even for odd $p$ and the characteristic is $2$ for $p=2$. The Yoneda product and the cup product on $H^\bullet(U_n,k)$ agree up to the sign $(-1)^{dd'}$ on classes of degrees $d,d'$. For a graded commutative algebra $A$ the twisted product $a*b=(-1)^{dd'}ab$ equals $ba$, and the map $a\mapsto(-1)^{d(d-1)/2}a$ on classes of degree $d$ is an isomorphism of graded algebras from $(A,\cdot)$ to $(A,*)$, because $\binom{d+d'}{2}=\binom d2+\binom{d'}2+dd'$. So the two products give isomorphic graded algebras, which is all that is used.

\end{proof}

\subsection{Induced modules vanish, and free modules are $z$-periodic}

Let $B=B_{n-1}=k[y_{n-1}]/(y_{n-1}^p)=\Dist(U_n/U_{n-1})$, regarded as a $U_n\rtimes T$-module by inflation, possibly with a shift of grading.

\begin{lemma}\label{lem:induced}
Let $N$ be a $U_n\rtimes T$-module.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $B\shift\nu\otimes N\cong D_n\otimes_{D_{n-1}}(N|_{D_{n-1}})\shift\nu$, naturally in $N$, and $z_{B\shift\nu\otimes N}=0$ in $\cC_n$. Hence $B\shift\nu\otimes N$ is zero in $\cK_n$.
\item If $W$ is a module that is free over $D_{n-1}$, then $z_W\colon W\to W(1)$ is an isomorphism in $\cC_n$. Consequently $\Hom_{\cC_n}(X,\Sigma^dW)=\Hom_{\cK_n}(X,\Sigma^dW)$ for all modules $X$ and all $d\in\bbZ$.

\end{enumerate}
\end{lemma}

\begin{proof}
(a) The isomorphism is the tensor identity \ref{I:lhs} for the normal Hopf subalgebra $D_{n-1}\subset D_n$, since $D_n\otimes_{D_{n-1}}k=B$ as a $D_n$-module. The class $z\otimes\id_{B\otimes N}$ is the Yoneda class of the exact sequence $Z\otimes(B\otimes N)$. By naturality of the tensor identity in the variable $Y=Z_i\otimes N$, this sequence is isomorphic to the image under the exact functor $D_n\otimes_{D_{n-1}}(-)$ of the sequence $(Z\otimes N)|_{D_{n-1}}$. The terms $Z_i$ of $Z$ are inflated from $U_n/U_{n-1}$, so every $f^{(a)}$ with $0<a<p^{n-1}$ annihilates them, and the cross terms of $\Delta(y_j)$ for $j<n-1$ vanish on $Z_i\otimes N$. Hence $D_{n-1}$ acts on $Z_i\otimes N$ through the second factor alone, and $(Z\otimes N)|_{D_{n-1}}$ is the tensor product of the exact sequence of graded vector spaces $Z$ with the $D_{n-1}$-module $N$; it is split exact. Its image under $D_n\otimes_{D_{n-1}}(-)$ is split exact as well, so the Yoneda class is zero.

(b) Cut the sequence $Z$ into short exact sequences. The morphism $z$ is the composite of their connecting morphisms, and the cone of each connecting morphism is a shift of the corresponding middle term $B\shift\nu$. By the octahedral axiom, the cone of $z$ lies in the thick subcategory generated by the modules $B\shift\nu$. Tensoring with $W$ is exact, and $B\shift\nu\otimes W\cong D_n\otimes_{D_{n-1}}W\shift\nu$ by (a) is graded free because $W$ is free over $D_{n-1}$. Hence $\cone(z)\otimes W=\cone(z_W)$ is zero in $\cC_n$. The same applies to every $\Sigma^dW(c)$, so all transition maps in Proposition~\ref{prop:localised-hom} are bijective for $N=W$.
\end{proof}

\section{Restriction of $SL_2$-modules: two weight counts}\label{sec:restriction}

This section computes the graded morphism groups in $\cK_n$ between restricted simple modules in degrees $\le 0$, and between restricted tilting modules of the window $[q-1,p^n-2]$ and restricted simple or tilting modules in all degrees. Recall $q=p^{n-1}$. For $0\le i<p^n$ we write $i=\sum_{j<n}i_jp^j$ with digits $0\le i_j\le p-1$, and call $i_{n-1}$ the top digit.

\subsection{Simple modules over $D_n$ and the Künneth formula}

\begin{lemma}\label{lem:kunneth}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $i<p^n$, the restriction of $L(i)$ to $U_n\rtimes T$ is the outer tensor product $J_{i_0+1}(i_0)\boxtimes\cdots\boxtimes J_{i_{n-1}+1}(i_{n-1}p^{n-1})$ of Jordan blocks over the factors $B_0,\dots,B_{n-1}$: the element $y_j$ acts on the $j$-th factor alone, as the generator $y$ of $B_j$, and the $j$-th factor is generated in weight $i_jp^j$.
\item For outer tensor products $M'=\boxtimes_jM'_j$ and $M=\boxtimes_jM_j$ of graded $B_j$-modules,
\[
\Ext^\bullet_{D_n}(M',M)=\bigotimes_j\Ext^\bullet_{B_j}(M'_j,M_j)
\]
compatibly with weights and with Yoneda composition, up to the Koszul sign.
\item Under the isomorphism of (b), multiplication by $z$ on $\Ext^\bullet_{D_n}(M',M)$ is, up to a nonzero scalar, the identity on the factors $j\le n-2$ tensored with the periodicity operator of Lemma~\textup{\ref{lem:one-factor-cohomology}} on the top factor $\Ext^\bullet_{B_{n-1}}(M'_{n-1},M_{n-1})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Steinberg's theorem \ref{I:steinberg}, $L(i)=\bigotimes_jL(i_j)^{(j)}$. On the $j$-fold twist $L(i_j)^{(j)}$ the divided power $f^{(a)}$ acts as $f^{(a/p^j)}$ if $p^j$ divides $a$ and as zero otherwise, and $f^{(b)}$ acts as zero on $L(i_j)$ for $b\ge p$. In the iterated coproduct $\Delta^{(n)}f^{(p^s)}=\sum_{a_0+\cdots+a_{n-1}=p^s}f^{(a_0)}\otimes\cdots\otimes f^{(a_{n-1})}$ a term acts nontrivially only if $a_j=m_jp^j$ with $0\le m_j\le p-1$ for all $j$; then $\sum_jm_jp^j=p^s$ forces $m_s=1$ and $m_j=0$ for $j\ne s$. So $y_s$ acts as $f$ on the $s$-th factor, and $L(i_s)$ restricted to $k[f]/(f^p)$ is the Jordan block of length $i_s+1$ generated in the highest weight $i_s$; after the twist this weight becomes $i_sp^s$.

(b) This is the Künneth formula for the tensor product of algebras $D_n=\bigotimes_jB_j$ \ref{I:textbook}.

(c) By Definition~\ref{def:z}, $z\cdot\eta=(z\otimes\id_M)\circ\eta$, where $z\otimes\id_M$ is the Yoneda class of the sequence $Z\otimes M$. The terms $Z_i$ of $Z$ are inflated from $U_n/U_{n-1}$, so $f^{(a)}$ with $0<a<q$ annihilates them. Hence on $Z_i\otimes M$ the cross terms of
\[
\Delta(y_{n-1})=y_{n-1}\otimes 1+1\otimes y_{n-1}+\sum_{0<a<q}f^{(a)}\otimes f^{(q-a)}
\]
vanish, and each $y_j$ with $j<n-1$ acts through $M$ alone. Therefore 
$$
Z\otimes M=M_0\boxtimes\cdots\boxtimes M_{n-2}\boxtimes(Z\otimes M_{n-1}),
$$ 
where $Z\otimes M_{n-1}$ is the tensor product of $B_{n-1}$-modules for the primitive coproduct of $y_{n-1}$. The middle terms of $Z\otimes M_{n-1}$ are free, so its Yoneda class is the periodicity class $x\cdot\id_{M_{n-1}}$ (respectively $\lambda\cdot\id_{M_{n-1}}$ for $p=2$) of Lemma~\ref{lem:one-factor-cohomology}, and composition with it is the periodicity operator, up to a nonzero scalar.
\end{proof}

\subsection{One factor: the weight bound}

Fix $j$, put $s=p^j$ and $B=k[y]/(y^p)$ with $y$ of weight $-2s$, and let $J_a=J_a(\,(a-1)s\,)$ and $J_b=J_b(\,(b-1)s\,)$, $1\le a,b\le p$, be Jordan blocks generated in weights $(a-1)s$ and $(b-1)s$, as in Lemma~\ref{lem:kunneth}(a). Write $g_a,g_b$ for their generators.

\begin{lemma}\label{lem:one-factor-maps}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every homogeneous $B$-linear map $J_a\to J_b$ is a scalar multiple of a map $g_a\mapsto y^tg_b$ with $\max(0,b-a)\le t\le b-1$; its weight is $(b-a)s-2st$.
\item $\Omega^{-1}J_m\cong J_{p-m}(\,(2p-m-1)s\,)$ for $1\le m\le p-1$, and $\Omega^{-1}J_p=0$. Consequently, for every integer $d$, $\Omega^{-d}J_b$ is a Jordan block of size $\sigma=b$ if $d$ is even and $\sigma=p-b$ if $d$ is odd, generated in weight $\gamma=(b-1)s+pds$ if $d$ is even and $\gamma=(2p-b-1)s+p(d-1)s$ if $d$ is odd.
\item For $d\ge 1$, a class in $\Ext^d_B(J_a,J_b)$ is a stable homogeneous map $J_a\to\Omega^{-d}J_b$, hence of the form $g_a\mapsto y^tg'$ with $g'$ the generator of $\Omega^{-d}J_b$ and $t\ge\max(0,\sigma-a)$; its weight is $w=\gamma-(a-1)s-2st$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A homogeneous map is determined by the image of $g_a$, which must be annihilated by $y^a$; so it is a multiple of $y^tg_b$ with $t+a\ge b$ and $t\le b-1$. (b) The injective hull of $J_m$ is $B\shift\nu$ with $g_m\mapsto y^{p-m}\cdot 1$, which requires $\nu-2(p-m)s=(m-1)s$, so $\nu=(2p-m-1)s$; the cokernel is $B\shift\nu/(y^{p-m})=J_{p-m}(\nu)$. Iterating, $\Omega^{-2}J_m\cong J_m(\,(m-1)s+2ps\,)$, and the formulas for general $d$ follow. (c) is (a) applied to the target $\Omega^{-d}J_b$.
\end{proof}

\begin{lemma}\label{lem:weight-bound}
Let $d\ge 0$. Every class of degree $d$ in $\Ext^d_B(J_a,J_b)$ has weight $w\le dps=dp^{j+1}$. Moreover:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $d=0$, then $w=0$ holds only for $a=b$ and scalar multiples of the identity;
\item if $d$ is even and positive, then $w=dps$ holds only for $a=b$ and scalar multiples of $x^{d/2}\cdot\id_{J_a}$, which is nonzero when $a\le p-1$;
\item if $p=2$ and $d\ge 1$, then every nonzero class has $a=b=1$ and weight exactly $w=2sd=dps$, and $\lambda^d\cdot\id_{J_1}$ is such a class.
\end{enumerate}
\end{lemma}

\begin{proof}
For $d=0$, $w=s[(b-a)-2t]$ with $t\ge\max(0,b-a)$, so $w\le-s|b-a|\le 0$, with equality only if $a=b$ and $t=0$.

For $d\ge 2$ even, $w=s[pd+(b-a)-2t]$ with $t\ge\max(0,b-a)$, so $(b-a)-2t\le-|b-a|$ and $w\le s[pd-|b-a|]\le dps$, with equality only if $a=b$ and $t=0$, that is for the class $g_a\mapsto g'$, which is the image of the identity under the periodicity isomorphism $\Omega^{-d}J_a\cong J_a(\,(a-1)s+pds\,)$, that is $x^{d/2}\cdot\id_{J_a}$ up to a scalar. It is nonzero in the stable category when $J_a$ is not free, that is when $a\le p-1$.

For $d$ odd, $w=s[p(d+1)-(a+b)-2t]$ with $t\ge\max(0,p-a-b)$. If $a+b\le p$ then $t\ge p-a-b$ gives $w\le s[p(d-1)+(a+b)]\le dps$; if $a+b>p$ then $w\le s[p(d+1)-(a+b)]<dps$. For odd $d$ the bound is attained as well, when $a+b=p$ and $t=0$; the lemma does not claim otherwise, and in the top factor only even degrees occur for odd $p$ (Proposition~\ref{prop:first-count}).

For $p=2$ the blocks are $J_1$ and the free block $J_2$. Classes of positive degree involving $J_2$ vanish, and $\Ext^d_B(J_1,J_1)$ is one-dimensional, spanned by $\lambda^d\cdot\id$, of weight $2sd$ by Lemma~\ref{lem:one-factor-cohomology}.

\end{proof}

\subsection{The first count: simple modules}

\begin{proposition}\label{prop:first-count}
Let $0\le i,i'<(p-1)q$, that is, let $i$ and $i'$ have top digit at most $p-2$. Then $\Hom^d_{\cK_n}(L(i'),L(i))=0$ for $d<0$, and $\Hom^0_{\cK_n}(L(i'),L(i))$ is $k\cdot\id$ if $i=i'$ and zero otherwise. In particular $L(i)$ is a nonzero object of $\cK_n$ with endomorphism ring $k$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:localised-hom},
\[
\Hom^d_{\cK_n}(L(i'),L(i))=\varinjlim_c\Ext^{d+\delta c}_{D_n}(L(i'),L(i))_{c\chi}.
\]
By Lemma~\ref{lem:kunneth}, the group at stage $c$ has a basis of tensor products of classes in the factors $\Ext^{d_j}_{B_j}(J_{i'_j+1},J_{i_j+1})$, of degrees $d_j\ge 0$ with $\sum_jd_j=d+\delta c$ and weights $w_j$ with $\sum_jw_j=c\chi=\delta c\,pq$. By Lemma~\ref{lem:weight-bound}, $w_j\le d_jp^{j+1}\le d_jq$ for $j\le n-2$ and $w_{n-1}\le d_{n-1}pq$. Put $S=\sum_{j\le n-2}d_j$ and $e=d_{n-1}-\delta c$, so that $d=S+e$. Summing the bounds,
\[
\delta c\,pq\le qS+pq\,d_{n-1}=qS+pq(\delta c+e),\qquad\text{that is}\qquad 0\le S+pe.
\]
If $e\le-1$ then $S\ge p|e|$ and $d=S+e\ge(p-1)|e|\ge 1$. If $e\ge 0$ then $d\ge 0$. So no class exists when $d<0$.

Let $d=0$. Then $S+e=0$ and $S+pe\ge 0$ give $(p-1)e\ge 0$, hence $e\ge 0$, hence $S=e=0$. Every lower factor has degree $d_j=0$, so $w_j\le 0$ for $j\le n-2$, while $w_{n-1}\le d_{n-1}pq=\delta c\,pq$. The total weight is $\delta c\,pq$, so $w_j=0$ for $j\le n-2$ and $w_{n-1}=d_{n-1}pq$. By Lemma~\ref{lem:weight-bound}(a) each lower factor class is a multiple of the identity, so $i'_j=i_j$ for $j\le n-2$. In the top factor the degree is $d_{n-1}=\delta c$, which is even when $p$ is odd, and Lemma~\ref{lem:weight-bound}(b), respectively (c) for $p=2$, shows that equality holds only for $i'_{n-1}=i_{n-1}$ and the class $z^c\cdot\id$ of the block $J_{i_{n-1}+1}$, which is nonzero because $i_{n-1}\le p-2$ makes the block non-free. So at every stage the group is the line spanned by $z^c\cdot\id$ if $i=i'$ and zero otherwise, and the transition maps are bijective.

\end{proof}

\subsection{Tilting modules in the window}

\begin{lemma}\label{lem:tilting-facts}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $r\ge 0$ and $0\le i\le p^{r+1}-1$, the module $L(i)\otimes\St_r$ is tilting, and each of its indecomposable summands is a $T_m$ with $m\ge p^r-1$ \cite[Lemma 3.3]{BEO}.
\item For $p^r-1\le m\le 2p^r-2$, $T_m$ is a direct summand of $\St_r\otimes L(m-p^r+1)$, hence projective as a $G_r$-module; for every $m\ge p^r-1$, $T_m$ is projective over $G_r$, hence free over $\Dist(U_r)$, and graded free when regarded as a $U_r\rtimes T$-module.
\item Every $m\ge q-1$ can be written uniquely as $m=r+qt$ with $q-1\le r\le 2q-2$ and $t\ge 0$, and then $T_m\cong T_r\otimes T_t^{(n-1)}$.
\item If an indecomposable tilting module $T_m$ is free over $D_{n-1}=\Dist(U_{n-1})$, then $m\ge q-1$. Consequently, for any tilting module $X$, the indecomposable summands of $\St_{n-1}\otimes X$ are $T_m$ with $m\ge q-1$.
\item $\Hom_G(k,T_{2q-2})\ne 0$.
\item Let $m\ge q-1$, and let $M$ be a tilting module or $M=L(i)$ with $i\le p^n-1$. Then $T_m\otimes M$ is tilting, and each of its indecomposable summands is a $T_{m'}$ with $m'\ge q-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Induction on $r$. For $r=0$, $\St_0=k$ and $L(i)=T_i$ for $i\le p-1$. Before the induction step we note the level-one fact that for $0\le i\le p-1$ the module $L(i)\otimes\St_1$ is tilting with summands $T_a$, $p-1\le a\le 2p-2$: it is a tensor product of tilting modules with weights in $[-(2p-2),2p-2]$, and it is projective over $G_1$ because $\St_1$ is \ref{I:steinberg-proj}, so each indecomposable summand $T_a$ is projective over $G_1$, hence free over $\Dist(U_1)=k[f]/(f^p)$, and therefore has two weights differing by $2(p-1)$, which forces $a\ge p-1$. For $r\ge 1$ write $i=i_0+pi'$ with $i_0\le p-1$ and $i'\le p^r-1$, and $\St_r=\St_1\otimes\St_{r-1}^{(1)}$ \ref{I:steinberg}. Then $L(i)\otimes\St_r=(L(i_0)\otimes\St_1)\otimes(L(i')\otimes\St_{r-1})^{(1)}$ is a direct sum of modules $T_a\otimes T_b^{(1)}$ with $p-1\le a\le 2p-2$ and, by induction, $b\ge p^{r-1}-1$; and $T_a\otimes T_b^{(1)}\cong T_{a+pb}$ by Donkin's formula \ref{I:tilting}, with $a+pb\ge p^r-1$.

(b) By (a), $\St_r\otimes L(m-p^r+1)$ is tilting, and its highest weight $m$ occurs with multiplicity one, so $T_m$ is one of its summands; it is projective over $G_r$ because $\St_r$ is. For $m\ge p^r-1$ write $m=a+p^rb$ with $p^r-1\le a\le 2p^r-2$; iterating Donkin's formula gives $T_m\cong T_a\otimes T_b^{(r)}$, which is projective over $G_r$ since $T_a$ is. Restriction to the subgroup scheme $U_r$ preserves projectivity, and a projective module over the local algebra $\Dist(U_r)$ is free; a $T$-equivariant free module over a graded local algebra is graded free.

(c) is the iterated Donkin formula.

(d) A nonzero free $D_{n-1}$-module has a generator of some weight $\varepsilon$ and a socle element of weight $\varepsilon-2(q-1)$. If $m\le q-2$, all weights of $T_m$ lie in $[-(q-2),q-2]$, an interval of length $2q-4<2q-2$. For the second statement, $\St_{n-1}\otimes X$ is tilting and projective over $G_{n-1}$ by \ref{I:steinberg-proj}, so its indecomposable summands are projective over $G_{n-1}$, hence graded free over $D_{n-1}$ as in the proof of (b), hence of the form $T_m$ with $m\ge q-1$ by the first statement.

(e) For $n=1$ we have $q=1$ and $T_{2q-2}=T_0=k$, so there is nothing to prove. Let $n=2$. The module $\St_1\otimes\St_1$ is tilting with highest weight $2p-2$, and $\Hom_G(k,\St_1\otimes\St_1)=\End_G(\St_1)=k$. Its indecomposable summands are $T_a$ with $p-1\le a\le 2p-2$ by (a). For $p-1\le a\le 2p-3$ the module $T_a$ has a good filtration whose factors $\nabla(b)$ all have $b\ne 0$ \ref{I:tilting}, and $\Hom_G(k,\nabla(b))=\Hom_B(k,k_b)=0$ for $b\ne 0$ by Frobenius reciprocity; so $\Hom_G(k,T_a)=0$ for these $a$, and the invariant line lies in a summand $T_{2p-2}$. For $n\ge 3$, $2q-2=\sum_{j=0}^{n-2}(2p-2)p^j$, so by (c) iterated, $T_{2q-2}\cong\bigotimes_{j=0}^{n-2}T_{2p-2}^{(j)}$, and the tensor product of the invariants is a nonzero invariant.

(f) Write $T_m=T_a\otimes T_b^{(n-1)}$ with $q-1\le a\le 2q-2$ as in (c). The module $\St_{n-1}\otimes T_{a-q+1}$ is tilting with highest weight $a$ of multiplicity one, so $T_a$ is one of its summands. If $M$ is tilting, $T_m\otimes M$ is tilting, and its summands are free over $D_{n-1}$ because $T_m$ is, so they are $T_{m'}$ with $m'\ge q-1$ by (d). If $M=L(i)$ with $i\le p^n-1$, then $T_m\otimes L(i)$ is a direct summand of $T_{a-q+1}\otimes(\St_{n-1}\otimes L(i))\otimes T_b^{(n-1)}$. The product of the first two factors is tilting by (a) with $r=n-1$, and it is projective over $G_{n-1}$, so by (d) and (c) it is a direct sum of modules $T_{a''}\otimes T_{b''}^{(n-1)}$ with $q-1\le a''\le 2q-2$. Each $T_{a''}\otimes T_{b''}^{(n-1)}\otimes T_b^{(n-1)}=T_{a''}\otimes(T_{b''}\otimes T_b)^{(n-1)}$ is a direct sum of modules $T_{a''}\otimes T_{b'''}^{(n-1)}\cong T_{a''+qb'''}$, by Donkin's formula iterated. So $T_m\otimes L(i)$ is a summand of a tilting module all of whose summands are $T_{m'}$ with $m'\ge q-1$.
\end{proof}

\begin{lemma}\label{lem:invariants}
Let $q-1\le r\le 2q-2$. The space $(T_r)^{U_{n-1}}$ of $U_{n-1}$-invariants in $T_r$ is spanned by weight vectors of weights $\nu$ with $-(2q-2)\le\nu\le 0$, and the weight $\nu=0$ occurs only for $r=2q-2$, with multiplicity one. The element $y_{n-1}$ annihilates $(T_r)^{U_{n-1}}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:tilting-facts}(b), $T_r$ is graded free over $D_{n-1}$; its $U_{n-1}$-invariants form the socle, spanned by the products of the free generators with $\prod_{j<n-1}y_j^{p-1}$. If a free generator has weight $\varepsilon$, the corresponding socle vector has weight $\nu=\varepsilon-2(q-1)$. Since $\varepsilon\le r\le 2q-2$, we get $\nu\le 0$, with equality only if $r=2q-2$ and $\varepsilon=r$ is the highest weight, which has multiplicity one. Also $\nu\ge-r\ge-(2q-2)$, since $\nu$ is a weight of $T_r$. Finally $y_{n-1}$ lowers weights by $2q$, and $\nu-2q<-(2q-2)\le-r$ is below the lowest weight of $T_r$, so $y_{n-1}$ annihilates every invariant.
\end{proof}

\subsection{The second count: tilting modules against simple and tilting modules}

\begin{proposition}\label{prop:second-count}
Let $q-1\le m\le p^n-2$ and let $M$ be a tilting module, or $M=L(i)$ with $i\le p^n-1$. Then $Y=T_m^*\otimes M$ is tilting, a direct sum of modules $T_{m'}$ with $m'\ge q-1$; one has $\Hom^d_{\cK_n}(T_m,M)=0$ for $d\ne 0$; and $\dim\Hom^0_{\cK_n}(T_m,M)=[Y:T_{2q-2}]$, the multiplicity of $T_{2q-2}$ as a direct summand of $Y$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:tilting-facts}(f) and self-duality of $T_m$, the module $Y$ is tilting with summands $T_{m'}$, $m'\ge q-1$. Since $\Hom^d_{\cK_n}(T_m,M)=\Hom^d_{\cK_n}(k,Y)$ by rigidity, it suffices to compute $\Hom^d_{\cK_n}(k,T_{m'})$ for $m'\ge q-1$, and we write $T_{m'}=T_r\otimes T_t^{(n-1)}$ as in Lemma~\ref{lem:tilting-facts}(c).

The module $T_{m'}$ is free over $D_{n-1}$ by Lemma~\ref{lem:tilting-facts}(b), so it is injective over $U_{n-1}$, and by \ref{I:lhs} inflation gives an isomorphism
\[
H^\bullet(U_n/U_{n-1},T_{m'}^{\,U_{n-1}})\xrightarrow{\ \sim\ }H^\bullet(U_n,T_{m'}),
\]
compatible with $T$ and with multiplication by $z$, which is inflated from $U_n/U_{n-1}$. Here $\Dist(U_n/U_{n-1})=B_{n-1}=k[y_{n-1}]/(y_{n-1}^p)$ with $y_{n-1}$ of weight $-2q$. Now $T_{m'}^{\,U_{n-1}}=(T_r)^{U_{n-1}}\otimes T_t^{(n-1)}$, because $U_{n-1}$ acts trivially on an $(n-1)$-fold Frobenius twist. On a vector $v\otimes w$ with $v$ invariant, $y_{n-1}=f^{(q)}$ acts as $v\otimes fw$: in $\Delta f^{(q)}=\sum_{a+b=q}f^{(a)}\otimes f^{(b)}$ the terms with $0<a<q$ vanish because $v$ is $U_{n-1}$-invariant, the term $f^{(q)}v\otimes w$ vanishes by Lemma~\ref{lem:invariants}, and $f^{(q)}$ acts as $f$ on the twisted factor. Hence, as a graded $B_{n-1}$-module,
\[
T_{m'}^{\,U_{n-1}}\cong\bigoplus_\nu k_\nu\otimes\big(T_t|_{k[f]/(f^p)}\big)^{(n-1)},
\]
one summand for each invariant line of weight $\nu$, where $-(2q-2)\le\nu\le 0$ by Lemma~\ref{lem:invariants}.

If $t\ge p-1$, then $T_t$ is free over $k[f]/(f^p)$ by Lemma~\ref{lem:tilting-facts}(b) at level $1$, so $T_{m'}^{\,U_{n-1}}$ is free over $B_{n-1}$ and $H^D(U_n,T_{m'})=0$ for $D\ge 1$; hence $\Hom^d_{\cK_n}(k,T_{m'})=0$ for all $d$ by Proposition~\ref{prop:localised-hom}. If $t\le p-2$, then $T_t=L(t)$ restricts to $k[f]/(f^p)$ as the Jordan block of length $t+1$ generated in weight $t$, so each summand is $J_{t+1}(\nu+qt)$ over $B_{n-1}$. By Lemma~\ref{lem:one-factor-maps}, for $e\ge 1$ the group $H^{2e}(B_{n-1},J_{t+1}(\nu+qt))$ is a line of weight $\nu-qt+2epq$, the weight of the socle of $\Omega^{-2e}J_{t+1}(\nu+qt)$, and $H^{2e+1}(B_{n-1},J_{t+1}(\nu+qt))$ is a line of weight $\nu+(t+2)q+2epq$, the weight of the socle of $\Omega^{-2e-1}J_{t+1}(\nu+qt)$, both nonzero because $J_{t+1}$ and $J_{p-t-1}$ are non-free.

By Proposition~\ref{prop:localised-hom}, a class of degree $D=d+\delta c$ and weight $c\chi$ with $c$ large contributes to $\Hom^d_{\cK_n}(k,T_{m'})$, and the transition maps are bijective in positive degrees because multiplication by $z$ is the periodicity operator of $H^{\ge 1}(B_{n-1},-)$ (Lemma~\ref{lem:one-factor-cohomology}). Let $p$ be odd, so $\chi=2pq$ and $\delta=2$. For $D=2e$ the weight condition $\nu-qt+2epq=2cpq$ reads $qt-\nu=pq\,d$; but $0\le qt-\nu\le(p-2)q+(2q-2)=pq-2$, so $d=0$, $t=0$ and $\nu=0$. For $D=2e+1$ the condition $\nu+(t+2)q+2epq=2cpq$ reads $\nu+(t+2)q=pq(1-d)$ with $1-d$ even; but $2\le\nu+(t+2)q\le pq$, and no even multiple of $pq$ lies in this interval, so there is no class of odd degree $D$. Let $p=2$, so $\delta=1$, $\chi=2q$, and only $t=0$ occurs; then $H^D(B_{n-1},k_\nu)$ is a line of weight $\nu+2qD$, and $\nu+2qD=2qc$ means $\nu=-2qd$; with $-(2q-2)\le\nu\le 0$ this forces $d=0$ and $\nu=0$.

So classes occur in degree $d=0$ only, one for each invariant line of weight zero with $t=0$; by Lemma~\ref{lem:invariants} this means $r=2q-2$ and $m'=2q-2$, with multiplicity one.
\end{proof}

\begin{remark}
Both inequalities in the proof are tight by exactly $2$, at $qt-\nu=pq-2$ and at $\nu+(t+2)q=2$.
\end{remark}

\subsection{No factorisation through free modules}

\begin{lemma}\label{lem:no-free-factor}
Let $M,N$ be $U_n\rtimes T$-modules such that every weight of $M$ is at least $-(p^n-2)$ and every weight of $N$ is at most $p^n-2$. Then no nonzero homomorphism $M\to N$ of $U_n\rtimes T$-modules factors through a graded free module. In particular the map $\Hom_{U_n\rtimes T}(M,N)\to\Hom_{\cC_n}(M,N)$ is injective.
\end{lemma}

\begin{proof}
A map through a graded free module is a sum of maps through modules $D_n\shift\nu$, free on one generator $g$ of weight $\nu$. Let $\alpha\colon M\to D_n\shift\nu$ and $\beta\colon D_n\shift\nu\to N$. If $\beta\ne 0$ then $\beta(g)\ne 0$ has weight $\nu$ in $N$, so $\nu\le p^n-2$. If $\alpha\ne 0$ then $\alpha(M)$ is a nonzero submodule of $D_n\shift\nu$, so it contains the socle, of weight $\nu-2(p^n-1)$; hence $\nu-2(p^n-1)\ge-(p^n-2)$, that is $\nu\ge p^n$. The two conditions are incompatible, so $\beta\alpha=0$.
\end{proof}

\subsection{The endomorphism algebra of the tilting modules in the window}

Let
\[
Q=\bigoplus_{m=q-1}^{p^n-2}T_m .
\]
By \ref{I:BEO} the splitting objects of $\cT_{n,p}$ are the direct sums of summands of $Q$.

\begin{proposition}\label{prop:end-algebra}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $q-1\le m,m'\le p^n-2$, restriction induces a bijection $\Hom_G(T_m,T_{m'})\to\Hom^0_{\cK_n}(T_m,T_{m'})$, and $\Hom^d_{\cK_n}(T_m,T_{m'})=0$ for $d\ne 0$. Hence restriction is an isomorphism of algebras $\End_G(Q)\cong\End^0_{\cK_n}(Q)$.
\item No nonzero $G$-homomorphism between two modules with weights in $[-(p^n-2),p^n-2]$ factors through a direct sum of modules $T_r$ with $r\ge p^n-1$. In particular $\End_{\cT_{n,p}}(Q)=\End_G(Q)$, and the nonzero map $T_{2q-2}\to k$ of Lemma~\textup{\ref{lem:tilting-facts}(e)} remains nonzero in $\Hom_{\cT_{n,p}}(T_{2q-2},T_0)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The vanishing for $d\ne 0$ is Proposition~\ref{prop:second-count} with $M=T_{m'}$. In degree zero consider the composite
\[
\Hom_G(T_m,T_{m'})\to\Hom_{U_n\rtimes T}(T_m,T_{m'})\to\Hom_{\cC_n}(T_m,T_{m'})\to\Hom_{\cK_n}(T_m,T_{m'}).
\]
The first map is injective, being a restriction. The second is injective by Lemma~\ref{lem:no-free-factor}, since the weights of $T_m$ and $T_{m'}$ lie in $[-(p^n-2),p^n-2]$. The third is bijective by Lemma~\ref{lem:induced}(b), since $T_{m'}$ is free over $D_{n-1}$ by Lemma~\ref{lem:tilting-facts}(b). So the composite is injective and multiplicative. By Proposition~\ref{prop:second-count} and self-duality, its target has dimension $\ell:=[T_m\otimes T_{m'}:T_{2q-2}]$. Its source satisfies
$$
\dim\Hom_G(T_m,T_{m'})=\dim\Hom_G(k,T_m\otimes T_{m'})=
$$
$$
=\sum_r[T_m\otimes T_{m'}:T_r]\dim\Hom_G(k,T_r)\ \ge\ \ell\cdot\dim\Hom_G(k,T_{2q-2})\ \ge\ \ell,
$$
by Lemma~\ref{lem:tilting-facts}(e). Hence the composite is bijective.

(b) By Lemma~\ref{lem:tilting-facts}(b), $T_r$ is graded free over $D_n$ for $r\ge p^n-1$, so the restriction of such a map factors through a graded free module and vanishes by Lemma~\ref{lem:no-free-factor}; since restriction is injective, the $G$-map is zero. The two consequences follow because $k$, $T_{2q-2}$ and the summands of $Q$ have weights in $[-(p^n-2),p^n-2]$.
\end{proof}

\begin{remark}
The second part of Proposition~\ref{prop:end-algebra} is also \cite[Proposition 3.5]{BEO}. In the proof of the first part the two inequalities are equalities, so $\dim\Hom_G(k,T_{2q-2})=1$ and $\Hom_G(k,T_r)=0$ for every other summand $T_r$ of $T_m\otimes T_{m'}$, whose indices satisfy $q-1\le r\le 2p^n-4$. This agrees with \cite[Lemma 3.6]{BEO}, by which $\Hom_G(k,T_r)\ne 0$ only for $r=2p^l-2$, and $2q-2$ is the only such number in this range.
\end{remark}

\section{The heart and its identification with $\Ver_{p^n}$ as an abelian category}\label{sec:heart}

The first count makes the restricted simple modules a simple-minded collection in $\cK_n$; this section constructs the corresponding heart $\cH_n$ and identifies it with $\Ver_{p^n}$ by Morita theory.

\subsection{Two lemmas on $t$-structures}

For a class $\mathcal X$ of objects of a triangulated category, $\filt(\mathcal X)$ denotes the smallest full subcategory containing $\mathcal X$ and $0$ and closed under extensions.

\begin{lemma}\label{lem:smc}
Let $\cT$ be a triangulated category and $S_1,\dots,S_r$ objects such that $\Hom(S_i,S_j[m])=0$ for all $i,j$ and all $m<0$, $\Hom(S_i,S_j)=0$ for $i\ne j$, and $\End(S_i)$ is a division ring for every $i$. Put
\[
\cD=\filt\{S_i[m]:m\in\bbZ\},\qquad\cD^{\le 0}=\filt\{S_i[m]:m\ge 0\},\qquad\cD^{\ge 0}=\filt\{S_i[m]:m\le 0\}.
\]
Then $\cD$ is a triangulated subcategory of $\cT$, the pair $(\cD^{\le 0},\cD^{\ge 0})$ is a bounded $t$-structure on $\cD$ with heart $\cH=\filt\{S_1,\dots,S_r\}$, and $\cH$ is an abelian category in which every object has finite length and $S_1,\dots,S_r$ are the simple objects, pairwise non-isomorphic.
\end{lemma}

Collections of objects with these properties are called simple-minded collections; the lemma is a special case of results of Al-Nofayee \cite{AlN} and Koenig and Yang \cite[Section 5]{KY}, and a short proof is given in Appendix~\ref{app:smc} to keep the paper self-contained.

The second lemma of this subsection compares Yoneda extensions in a heart with morphisms in the ambient triangulated category.

\begin{lemma}\label{lem:heart-ext}
Let $\cH$ be the heart of a $t$-structure on a triangulated category $\cT$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For a short exact sequence $\varsigma\colon 0\to A\to B\to C\to 0$ in $\cH$ there is exactly one morphism $\partial_\varsigma\colon C\to A[1]$ completing it to a distinguished triangle, and it is natural in $\varsigma$.
\item For a Yoneda extension $\mathcal E$ of $X$ by $Y$ of length $d$, cut into short exact sequences $\varsigma_1,\dots,\varsigma_d$, the composite $\varepsilon_d(\mathcal E)=\partial_{\varsigma_d}[d-1]\circ\cdots\circ\partial_{\varsigma_1}\in\Hom_\cT(X,Y[d])$ depends only on the Yoneda class of $\mathcal E$. The resulting map $\varepsilon_d\colon\Ext^d_\cH(X,Y)\to\Hom_\cT(X,Y[d])$ is additive, natural in $X$ and $Y$, and carries the splicing of extensions to composition.
\item $\varepsilon_1$ is bijective.
\item Suppose that every object $X$ of $\cH$ is a quotient of an object $P_X$ with $\Hom_\cT(P_X,Y[m])=0$ for all $Y\in\cH$ and all $m\ge 1$. Then $\varepsilon_d$ is bijective for every $d\ge 0$.
\item If $\cT$ is tensor triangulated, $\cH$ is closed under the tensor product and $-\otimes Z$ is exact on $\cH$, then $\varepsilon_d(\mathcal E\otimes Z)=\varepsilon_d(\mathcal E)\otimes Z$.
\item An exact functor of triangulated categories that restricts to an exact functor between hearts commutes with $\varepsilon_d$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use that short exact sequences of $\cH$ are the distinguished triangles with all three terms in $\cH$, that $\cH$ is closed under extensions, and that $\Hom_\cT(A,C[-1])=0$ for $A,C\in\cH$.

(a) Let $\partial,\partial'$ be two such morphisms. The identities of $A$ and $B$ extend to a morphism of triangles $(1,1,\varphi)$ with $\varphi g=g$ and $\partial'\varphi=\partial$, where $g\colon B\to C$. From $(\varphi-1)g=0$ and the exact sequence $\Hom(A[1],C)\to\Hom(C,C)\to\Hom(B,C)$ we get $\varphi-1=\psi\partial$ with $\psi\in\Hom(A[1],C)=0$. So $\partial'=\partial$. Naturality is proved in the same way.

(b) A morphism of exact sequences which is the identity on both ends induces morphisms $\kappa_i$ on the intermediate kernels, with $\kappa_0=1$ and $\kappa_d=1$, and by (a) $\partial_{\varsigma'_i}\kappa_{i-1}=\kappa_i[1]\partial_{\varsigma_i}$; moving the $\kappa_i$ through the composite shows $\varepsilon_d(\mathcal E')=\varepsilon_d(\mathcal E)$. The pieces of a splice are the pieces of the two sequences, so splicing goes to composition. The push-out of $\varsigma_d$ along $a\colon Y\to Y'$ comes with a morphism of short exact sequences $(a,\ast,1)$, so $\partial_{a\varsigma_d}=a[1]\partial_{\varsigma_d}$; dually for pull-backs. Additivity: a direct sum of two short exact sequences is a short exact sequence whose triangle is the direct sum of the two triangles, so by the uniqueness in (a) $\varepsilon_d(\mathcal E\oplus\mathcal E')=\varepsilon_d(\mathcal E)\oplus\varepsilon_d(\mathcal E')$ as a morphism $X\oplus X\to(Y\oplus Y)[d]$; the Baer sum $\mathcal E+\mathcal E'$ is the pull-back along the diagonal $X\to X\oplus X$ of the push-out along the codiagonal $Y\oplus Y\to Y$ of $\mathcal E\oplus\mathcal E'$, so by naturality $\varepsilon_d(\mathcal E+\mathcal E')=\nabla_Y[d]\circ(\varepsilon_d(\mathcal E)\oplus\varepsilon_d(\mathcal E'))\circ\Delta_X=\varepsilon_d(\mathcal E)+\varepsilon_d(\mathcal E')$.

(c) If $\partial_\varsigma=0$, then $1_C$ lifts to a section of $g$ and $\varsigma$ splits. Conversely, complete $\varphi\colon C\to A[1]$ to a triangle $A\to B\to C\to A[1]$; then $B\in\cH$, the triangle is a short exact sequence $\varsigma$, and $\partial_\varsigma=\varphi$ by (a).

(d) By (c), $P_X$ is projective in $\cH$. Let $\varsigma_X\colon 0\to\Omega X\to P_X\to X\to 0$. Splicing with $\varsigma_X$ is a bijection $\Ext^{d-1}_\cH(\Omega X,Y)\to\Ext^d_\cH(X,Y)$ for $d\ge 2$. Composition with $\partial_{\varsigma_X}$ is a bijection $\Hom(\Omega X,Y[d-1])\to\Hom(X,Y[d])$ for $d\ge 2$, because $\Hom(P_X,Y[d-1])=0=\Hom(P_X,Y[d])$ in the long exact sequence of the triangle. The square formed with $\varepsilon_{d-1}$ and $\varepsilon_d$ commutes by (b). Induct from $d=1$, where (c) applies to all pairs.

(e), (f) An exact functor sends the triangle of $\varsigma$ to a triangle on the image sequence, whose third map is $\partial$ of the image sequence by the uniqueness in (a).
\end{proof}

By Proposition~\ref{prop:first-count}, Lemma~\ref{lem:smc} applies in $\cK_n$ to the restricted modules $L(i)|$, $0\le i<(p-1)q$. We write $\cH_n$ for the resulting heart and $\cD_n\subset\cK_n$ for the triangulated subcategory. Thus $\cH_n$ is a $k$-linear abelian category of finite length with $(p-1)q$ simple objects $L(i)|$, each with endomorphism ring $k$.

\begin{lemma}\label{lem:top-digit}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $i<p^n$ has top digit $p-1$, then $L(i)$ is zero in $\cK_n$.
\item Every $G$-module all of whose weights have absolute value at most $p^n-2$ restricts to an object of $\cH_n$; in particular every $T_m$ with $m\le p^n-2$ does.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \ref{I:steinberg}, $L(i)=L(i')\otimes L(p-1)^{(n-1)}$ with $i'<q$, and by Lemma~\ref{lem:kunneth}(a) the restriction of $L(p-1)^{(n-1)}$ to $U_n\rtimes T$ is the free block $J_p(\,(p-1)q\,)$ over $B_{n-1}$ with trivial lower factors, that is, the inflated module $B_{n-1}\shift{(p-1)q}$. By Lemma~\ref{lem:induced}(a), $L(i)|=L(i')|\otimes B_{n-1}\shift{(p-1)q}$ is zero in $\cK_n$.

(b) The composition factors of such a module are $L(i)$ with $i\le p^n-2$; those with top digit $p-1$ are zero in $\cK_n$ by (a), and the others are simple objects of $\cH_n$. A short exact sequence of modules gives a triangle in $\cC_n$ and hence in $\cK_n$, and $\cH_n$ is closed under extensions.
\end{proof}

\subsection{The projective generator}

\begin{proposition}\label{prop:projective-generator}
The object $Q|=\bigoplus_{m=q-1}^{p^n-2}T_m|$ is a projective generator of $\cH_n$, and \linebreak $\Hom_{\cK_n}(Q,Y[d])=0$ for every $Y\in\cH_n$ and every $d\ne 0$. The summands $T_m|$ are pairwise non-isomorphic indecomposable projective objects of $\cH_n$ with local endomorphism rings $\End_G(T_m)$, and $L(0)|=k$ is the simple top of $T_{2q-2}|$.
\end{proposition}

\begin{proof}
For $d<0$ the vanishing holds for every object of the heart of a $t$-structure. For $d>0$ it holds for simple $Y=L(i)|$ by Proposition~\ref{prop:second-count}, and then for every $Y\in\cH_n$ by induction on the length, using the long exact sequences of the triangles coming from short exact sequences in $\cH_n$. Since $\Ext^1_{\cH_n}(X,Y)=\Hom_{\cK_n}(X,Y[1])$ for $X,Y\in\cH_n$ (Lemma~\ref{lem:heart-ext}(c)), $Q|$ is projective in $\cH_n$.

Each $T_m|$ lies in $\cH_n$ by Lemma~\ref{lem:top-digit}(b), and its endomorphism ring in $\cH_n$ is $\End_G(T_m)$ by Proposition~\ref{prop:end-algebra}(a), which is local; so $T_m|$ is nonzero and indecomposable. Two summands $T_m|$ and $T_{m'}|$ with $m\ne m'$ are non-isomorphic in $\cH_n$: an isomorphism and its inverse would lift, by Proposition~\ref{prop:end-algebra}(a), to $G$-maps whose composites are the identities, since the restriction map is an isomorphism of algebras $\End_G(T_m\oplus T_{m'})\cong\End^0_{\cK_n}(T_m\oplus T_{m'})$.

An indecomposable projective object $P$ of finite length with local endomorphism ring has a simple quotient, and two such objects $P$, $P'$ with a common simple quotient $S$ are isomorphic: lifting the surjections $\pi\colon P\to S$ and $\pi'\colon P'\to S$ along each other gives $a\colon P\to P'$ and $b\colon P'\to P$ with $\pi\circ(1-ba)=0$; if $ba$ were not invertible, $1-ba$ would be invertible in the local ring $\End(P)$ and $\pi$ would vanish, so $ba$ is invertible, $P$ is a summand of $P'$, and $P'\cong P$ by indecomposability. Hence the $(p-1)q$ pairwise non-isomorphic objects $T_m|$ have $(p-1)q$ pairwise non-isomorphic simple quotients, which are all the simple objects of $\cH_n$. Every object of finite length is then a quotient of a finite direct sum of copies of $Q|$, by induction on the length and projectivity. Finally $\Hom^0_{\cK_n}(T_{2q-2},L(0))$ has dimension $[T_{2q-2}:T_{2q-2}]=1$ by Proposition~\ref{prop:second-count}, so the simple top of $T_{2q-2}|$ is $L(0)|=k$.
\end{proof}

\subsection{Morita equivalence with $\Ver_{p^n}$}

\begin{theorem}\label{thm:abelian-equivalence}
There is an equivalence of $k$-linear abelian categories $\Theta_n\colon\Ver_{p^n}\to\cH_n$ with $\Theta_n(F(T_m))\cong T_m|$ for $q-1\le m\le p^n-2$ and $\Theta_n(\one)\cong k$, such that on $\End_{\Ver_{p^n}}(F(Q))=\End_{\cT_{n,p}}(Q)=\End_G(Q)$ it is the restriction isomorphism of Proposition~\textup{\ref{prop:end-algebra}(a)}.
\end{theorem}

\begin{proof}
By \ref{I:BEO}, the splitting objects of $\cT_{n,p}$ are the direct sums of summands of $Q$, the functor $F\colon\cT_{n,p}\to\Ver_{p^n}$ is fully faithful, and the projective objects of $\Ver_{p^n}$ are the images of the splitting objects. Hence $F(Q)$ is a projective generator of $\Ver_{p^n}$ with endomorphism algebra $A:=\End_{\cT_{n,p}}(Q)=\End_G(Q)$, the last equality by Proposition~\ref{prop:end-algebra}(b). By Proposition~\ref{prop:projective-generator}, $Q|$ is a projective generator of $\cH_n$ with endomorphism algebra $\End^0_{\cK_n}(Q)\cong\End_G(Q)=A$, the isomorphism being restriction. Both $\Ver_{p^n}$ and $\cH_n$ are $k$-linear abelian categories of finite length with finite-dimensional morphism spaces, so the functors $\Hom(F(Q),-)$ and $\Hom(Q|,-)$ are equivalences onto the category of finite-dimensional right $A$-modules. Composing one with a quasi-inverse of the other gives $\Theta_n$. Under $\Hom(F(Q),-)$ the object $F(T_m)$ corresponds to $e_mA$, where $e_m$ is the idempotent of $A$ projecting onto $T_m$, and under $\Hom(Q|,-)$ the object $T_m|$ corresponds to $e_mA$ as well, because the restriction isomorphism preserves the idempotents $e_m$; so $\Theta_n(F(T_m))\cong T_m|$. Simple tops correspond to simple tops. In $\Ver_{p^n}$ the unit $\one=F(T_0)$ is simple, and $\Hom_{\Ver_{p^n}}(F(T_{2q-2}),\one)=\Hom_{\cT_{n,p}}(T_{2q-2},T_0)\ne 0$ by Proposition~\ref{prop:end-algebra}(b), so $\one$ is the simple top of the indecomposable projective $F(T_{2q-2})$; in $\cH_n$ the simple top of $T_{2q-2}|$ is $k$ by Proposition~\ref{prop:projective-generator}. Hence $\Theta_n(\one)\cong k$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:abelian-equivalence} uses nothing about the tensor structure of $\Ver_{p^n}$ beyond the facts that $\one$ is simple and that $F$ is fully faithful. Newton \cite[Theorem 2]{N} describes the abelian category $\Ver_{p^n}$ as a Serre quotient of a category of $SL_2$-modules through the same generator $Q$; the present description realises it inside a triangulated category, which is what gives access to the extension groups.
\end{remark}

\section{Extension groups as graded morphisms, and the ring}\label{sec:ring}

We now identify the Yoneda algebra of the unit with the weight-zero part of the localised cohomology ring and prove Theorem A.

\subsection{Extension groups of $\Ver_{p^n}$ as graded morphisms}

Lemma~\ref{lem:heart-ext}(d) applies to the heart $\cH_n$, because Proposition~\ref{prop:projective-generator} provides the required objects.

\begin{corollary}\label{cor:ext-hom}
For all objects $X,Y$ of $\Ver_{p^n}$ there are isomorphisms
\[
\Ext^\bullet_{\Ver_{p^n}}(X,Y)\cong\Hom^\bullet_{\cK_n}(\Theta_nX,\Theta_nY),
\]
compatible with Yoneda products. In particular, as graded algebras,
\[
\Ext^\bullet_{\Ver_{p^n}}(\one,\one)\cong\Hom^\bullet_{\cK_n}(k,k)=\Big(H^\bullet(U_n,k)[z^{-1}]\Big)_{\text{weight }0},
\]
the product on the right being the cup product.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:abelian-equivalence} identifies Yoneda algebras in $\Ver_{p^n}$ with Yoneda algebras in $\cH_n$. Apply Lemma~\ref{lem:heart-ext}(d) in $\cD_n\subset\cK_n$, with $P_X$ a finite direct sum of copies of $Q|$; the hypothesis is Proposition~\ref{prop:projective-generator}. The last equality is Proposition~\ref{prop:localised-hom}.

\end{proof}

\subsection{The naming of the ring}

\begin{proposition}\label{prop:naming}
The graded algebra $\big(H^\bullet(U_n,k)[z^{-1}]\big)_{\text{weight }0}$ is isomorphic to $E_{n-1}(p)$. Explicitly, in the notation of Lemma~\textup{\ref{lem:cohomology-ring}}, put
\[
x_i=x'_{n-i}\ \text{ and }\ \xi_i=\lambda_{n+1-i}\quad(p\text{ odd}),\qquad x_i=\lambda_{n-i}\quad(p=2),\qquad 1\le i\le n-1 .
\]
Then the weight-zero part of $H^\bullet(U_n,k)[z^{-1}]$ has a basis consisting of the elements $\mathfrak m\,z^{-c}$, where $\mathfrak m$ runs over the monomials in the $x_i,\xi_i$ \textup{(}respectively in the $x_i$\textup{)} whose weight is divisible by $\chi$, and $c=\wt(\mathfrak m)/\chi$; the degree of $\mathfrak m\,z^{-c}$ is $\deg(\mathfrak m)-\delta c$, and the assignment $\mathfrak m\,z^{-c}\mapsto\mathfrak m$ is an isomorphism of graded algebras onto $\Int(R(n-1,p))=E_{n-1}(p)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:cohomology-ring}, $H^\bullet(U_n,k)[z^{-1}]$ has a basis of elements $\mathfrak m\,z^{-c}$ with $\mathfrak m$ a monomial in the generators other than $z$, that is in the $x'_j$ ($j\le n-1$) and the $\lambda_j$ ($j\le n$) for $p$ odd, and in the $\lambda_j$ ($j\le n-1$) for $p=2$; such an element has weight zero if and only if $\wt(\mathfrak m)=c\chi$, and then its degree is $\deg(\mathfrak m)-\delta c$. Assign to each generator $g$ the rational number $|g|=\deg(g)-\delta\wt(g)/\chi$. For $p$ odd, $|x'_j|=2-2p^{j-n}$ and $|\lambda_j|=1-2p^{j-1-n}$; for $p=2$, $|\lambda_j|=1-2^{j-n}$. Extended multiplicatively, $|\mathfrak m|=\deg(\mathfrak m)-\delta\wt(\mathfrak m)/\chi$ is the degree of $\mathfrak m\,z^{-c}$ when $\mathfrak m$ occurs.

For $p=2$, the weight of $\mathfrak m=\prod_j\lambda_j^{e_j}$ is $\sum_je_j2^j$, and $\chi=2^n$ divides it if and only if $|\mathfrak m|=\sum_je_j-\sum_je_j2^{j-n}$ is an integer. For $p$ odd, all weights are even, $\wt(\mathfrak m)/2=\sum_ja_jp^j+\sum_je_jp^{j-1}$ for $\mathfrak m=\prod_j(x'_j)^{a_j}\lambda_j^{e_j}$, and $\chi\mid\wt(\mathfrak m)$ means $p^n\mid\wt(\mathfrak m)/2$, which is equivalent to $|\mathfrak m|\in\bbZ$; reducing modulo $p$ shows $e_1=0$, so $\lambda_1$ never occurs. With the renaming of the statement, $|x_i|=2-2p^{-i}$ and $|\xi_i|=1-2p^{-i}$ for $p$ odd, and $|x_i|=1-2^{-i}$ for $p=2$, which are the degrees of the generators of $R(n-1,p)$ in Definition~\ref{def:E}, and the monomials that occur are those of integer degree.

Products: $(\mathfrak m\,z^{-c})(\mathfrak m'\,z^{-c'})=\mathfrak m\mathfrak m'\,z^{-c-c'}$ because $z$ is central (of even degree for $p$ odd). The $x'_j$ are central, the $\lambda_j$ anticommute and square to zero for $p$ odd, and everything commutes for $p=2$. In $R(n-1,p)$ the $x_i$ have even degree and the $\xi_i$ have odd degree in the sense of \cite[Section 2]{BE}, so they satisfy the same commutation rules. Hence $\mathfrak m\,z^{-c}\mapsto\mathfrak m$ is an isomorphism of graded algebras onto $\Int(R(n-1,p))=E_{n-1}(p)$. For $n=1$ both sides are $k$.
\end{proof}

\begin{theorem}\label{thm:A}
For every prime $p$ and every $n\ge 1$ there is an isomorphism of graded $k$-algebras $\Ext^\bullet_{\Ver_{p^n}}(\one,\one)\cong E_{n-1}(p)$, namely the composite of the isomorphisms of Corollary~\textup{\ref{cor:ext-hom}} and Proposition~\textup{\ref{prop:naming}}.
\end{theorem}

\begin{proof}
Combine Corollary~\ref{cor:ext-hom} and Proposition~\ref{prop:naming}.
\end{proof}

\begin{remark}\label{rem:computations}
Theorem~\ref{thm:A} is consistent with the computations in print. For $p=2$, Proposition~\ref{prop:naming} gives for $\Ver_4$ the ring $k[u]$ with $u=\lambda_1^2z^{-1}$ of degree $1$, and for $\Ver_8$ the ring $k[u,v,w]/(uw-v^2)$ with $u=\lambda_2^2z^{-1}$, $v=\lambda_1^2\lambda_2z^{-1}$, $w=\lambda_1^4z^{-1}$ of degrees $1,2,3$; both agree with \cite[Section 5.2]{BE18}. Benson and Etingof report in \cite{BE} that the algebras $\Ext^\bullet_{\Ver_{p^n}}(\one,\one)$, computed by machine from minimal resolutions over $\End_G(Q)$, agree with $E_{n-1}(p)$, in dimensions and algebra structure, for $\Ver_8$ in all degrees, for $\Ver_{16}$, $\Ver_{27}$, $\Ver_{81}$ and $\Ver_{125}$ up to degree $40$, and for $\Ver_{32}$ up to degree $26$ (their indexing shifted by one to that of the present paper); these are independent checks of Theorem~\ref{thm:A} in those ranges.

\end{remark}

\section{The tensor structure of the heart}\label{sec:tensor}

For the second statement of the conjecture we need the equivalence of Theorem~\ref{thm:abelian-equivalence} to be one of symmetric tensor categories; this section shows that $\cH_n$ is closed under the tensor product of $\cK_n$ and identifies the resulting tensor structure.

\subsection{Tensor products of objects of the heart}

\begin{lemma}\label{lem:twist-shift}
Let $0\le b\le p-2$ and let $N$ be a $U_n\rtimes T$-module. In $\cK_n$,
\[
N\otimes L(b)^{(n-1)}\otimes k_{p^n}\cong N\otimes L(p-2-b)^{(n-1)}[1],\qquad N\otimes L(b)^{(n-1)}\otimes k_{-p^n}\cong N\otimes L(p-2-b)^{(n-1)}[-1].
\]
Consequently every $G$-module restricts to an object of $\cD_n$.
\end{lemma}

\begin{proof}
Let $J_a(\mu)$ denote the $B_{n-1}$-module inflated to $U_n\rtimes T$ that is a Jordan block of length $a\le p$ generated in weight $\mu$; so $L(b)^{(n-1)}|=J_{b+1}(qb)$ by Lemma~\ref{lem:kunneth}(a). There is an exact sequence
\[
0\to J_{p-a}(\mu-2qa)\to J_p(\mu)\to J_a(\mu)\to 0 ,
\]
the middle term being the free $B_{n-1}$-module generated in weight $\mu$ and the first map multiplication by $y_{n-1}^a$. Tensor it with $N$; the middle term becomes zero in $\cK_n$ by Lemma~\ref{lem:induced}(a). So $N\otimes J_a(\mu)\cong N\otimes J_{p-a}(\mu-2qa)[1]$ in $\cK_n$. With $a=b+1$ and $\mu=qb+p^n$ the right-hand side involves $J_{p-1-b}(q(p-2-b))=L(p-2-b)^{(n-1)}|$, which gives the first isomorphism. The second follows by applying the first to $p-2-b$ and tensoring with $k_{-p^n}$.

A simple $G$-module is $L(a')\otimes L(b)^{(n-1)}\otimes L(a_1)^{(n)}$ with $a'<q$ and $b\le p-1$, by \ref{I:steinberg}. The group $U_n$ acts trivially on the $n$-fold twist, so $L(a_1)^{(n)}$ restricts to $\bigoplus_mk_{p^nm}$, $m$ running over the weights of $L(a_1)$ with multiplicity. If $b=p-1$ the restriction is zero in $\cK_n$ by Lemma~\ref{lem:top-digit}(a). Otherwise, applying the two isomorphisms $|m|$ times, each summand $L(a'+qb)|\otimes k_{p^nm}$ is isomorphic to $L(a'+qb_m)|[m]$ with $b_m=b$ for $m$ even and $b_m=p-2-b$ for $m$ odd, an object of $\cD_n$. So every simple $G$-module, and by extension closure every $G$-module, restricts into $\cD_n$.
\end{proof}

\begin{proposition}\label{prop:tensor-heart}
The heart $\cH_n$ is closed under the tensor product and the duality of $\cK_n$. With these, $\cH_n$ is a finite symmetric tensor category over $k$ with enough projectives: a $k$-linear abelian category of finite length with finite-dimensional morphism spaces and finitely many simple objects, rigid, with exact tensor product and $\End(k)=k$.
\end{proposition}

\begin{proof}
Duality: $L(i)^*\cong L(i)$ and duality is exact on triangles, so it preserves $\filt\{L(i)|\}=\cH_n$. Tensor products: let $X,Y\in\cH_n$.

First, $X\otimes Y\in\cD_n$: $X$ and $Y$ are iterated extensions of simple objects, the tensor product is exact on triangles, so $X\otimes Y$ lies in the extension closure of the objects $L(i)|\otimes L(j)|$; each of these is the restriction of a $G$-module, so it lies in $\cD_n$ by Lemma~\ref{lem:twist-shift}, and $\cD_n$ is closed under extensions.

Second, $\Hom_{\cK_n}(Q,(X\otimes Y)[d])=0$ for $d\ne 0$. By rigidity this group is $\Hom_{\cK_n}(Q\otimes X^*,Y[d])$. For $X=L(i)|$, each $T_m\otimes L(i)$ is tilting with summands $T_r$, $r\ge q-1$, by Lemma~\ref{lem:tilting-facts}(f); the summands with $r\ge p^n-1$ are graded free over $D_n$ by Lemma~\ref{lem:tilting-facts}(b), hence zero in $\cC_n$, and the others are summands of $Q$. So the group vanishes by Proposition~\ref{prop:projective-generator}. For general $X$, use the long exact sequences in the variable $X$ along a composition series.

Third, an object $W$ of $\cD_n$ with $\Hom_{\cK_n}(Q,W[d])=0$ for all $d\ne 0$ lies in $\cH_n$. Let $H^d(W)\in\cH_n$ be the cohomology objects of the bounded $t$-structure. For $V\in\cD_n^{\le-1}$, which is an iterated extension of objects $L(i)|[m]$ with $m\ge 1$, we have $\Hom(Q,V)=0$ by Proposition~\ref{prop:projective-generator}; and $\Hom(Q,\cD_n^{\ge 1})=0$ by the axioms of a $t$-structure. Applying $\Hom(Q,-)$ to the truncation triangles gives $\Hom(Q,W[d])=\Hom(Q,H^d(W))$ for every $d$. Since $Q|$ is a generator, $H^d(W)=0$ for $d\ne 0$, so $W\cong H^0(W)\in\cH_n$. Hence $X\otimes Y\in\cH_n$.

The tensor product is exact in each variable on $\cH_n$ because it is exact on triangles and the short exact sequences of $\cH_n$ are the triangles in it. The symmetry, evaluation and coevaluation morphisms are those of modules. $\End(k)=k$ by Proposition~\ref{prop:first-count}. Finite length, the number of simple objects and the existence of enough projectives are Lemma~\ref{lem:smc} and Proposition~\ref{prop:projective-generator}; morphism spaces are finite-dimensional by Proposition~\ref{prop:first-count} and finite length.
\end{proof}

\subsection{The functor from tilting modules and the recognition of the heart}

Restriction to $U_n\rtimes T$ followed by the quotient functors to $\cC_n$ and $\cK_n$ is a $k$-linear symmetric monoidal functor $\cT_p\to\cK_n$. It takes values in $\cH_n$ and annihilates $\cI_n$: a tilting module is a direct sum of modules $T_m$; those with $m\le p^n-2$ lie in $\cH_n$ by Lemma~\ref{lem:top-digit}(b), and those with $m\ge p^n-1$ are graded free over $D_n$ by Lemma~\ref{lem:tilting-facts}(b), hence zero in $\cC_n$. So it induces a $k$-linear symmetric monoidal functor
\[
\mathsf E\colon\cT_{n,p}\to\cH_n .
\]

\begin{proposition}\label{prop:E-faithful}
The functor $\mathsf E$ is faithful. It induces bijections on morphisms between splitting objects of $\cT_{n,p}$, and every projective object of $\cH_n$ is isomorphic to $\mathsf E(Q')$ for a splitting object $Q'$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:end-algebra}(a), $\mathsf E$ is bijective on morphisms between direct sums of summands of $Q$, which are the splitting objects by \ref{I:BEO}. Every projective object of $\cH_n$ is a direct summand of some $\mathsf E(Q^{\oplus r})$ by Proposition~\ref{prop:projective-generator}; since $\End_{\cT_{n,p}}(Q^{\oplus r})\to\End_{\cH_n}(Q^{\oplus r}|)$ is an isomorphism of algebras, the corresponding idempotent lifts, and $\cT_{n,p}$ is Karoubian, so the lifted idempotent has an image $Q'$ with $\mathsf E(Q')$ the given object. Faithfulness: let $f\colon X\to Y$ in $\cT_{n,p}$ with $\mathsf E(f)=0$. For a splitting object $Q'$, the morphism $1_{Q'}\otimes f$ lies between splitting objects, because the splitting objects form a tensor ideal, and $\mathsf E(1_{Q'}\otimes f)=1\otimes\mathsf E(f)=0$; so $1_{Q'}\otimes f=0$ by the bijectivity just proved. Since $\cT_{n,p}$ is separated \ref{I:BEO}, that is, since the splitting objects detect morphisms, $f=0$.
\end{proof}

\begin{theorem}\label{thm:tensor-equivalence}
For every prime $p$ and every $n\ge 1$ there is an equivalence of symmetric tensor categories $\Theta_n\colon\Ver_{p^n}\to\cH_n$ with $\Theta_n\circ F\cong\mathsf E$ as symmetric monoidal functors. It sends $\one$ to $k$ and $F(T_m)$ to $T_m|$, and it may be taken to be the equivalence of Theorem~\textup{\ref{thm:abelian-equivalence}}.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:tensor-heart}, $\cH_n$ is a finite symmetric tensor category, and by Proposition~\ref{prop:E-faithful}, $\mathsf E\colon\cT_{n,p}\to\cH_n$ is a faithful symmetric monoidal functor. Since $\Ver_{p^n}$ is the abelian envelope of $\cT_{n,p}$ in the symmetric sense \ref{I:BEO}, $\mathsf E$ extends to a symmetric tensor functor $\Theta_n\colon\Ver_{p^n}\to\cH_n$ with $\Theta_n\circ F\cong\mathsf E$; it is exact and faithful \ref{I:textbook}. Now $\Theta_n$ sends the projective generator $F(Q)$ to $Q|$ and induces on $\End(F(Q))=\End_{\cT_{n,p}}(Q)$ the map $\mathsf E$, which is the restriction isomorphism of Proposition~\ref{prop:end-algebra}(a). An exact functor between abelian categories with projective generators which induces an equivalence between the full subcategories of finite direct sums of copies of the generators is an equivalence: it is fully faithful on all objects by presenting them by the generators and using the five lemma, and essentially surjective because every object of $\cH_n$ is a cokernel of a morphism between finite direct sums of copies of $Q|$. So $\Theta_n$ is an equivalence of symmetric tensor categories, and it agrees with the equivalence of Theorem~\ref{thm:abelian-equivalence} on the projective generator, hence is isomorphic to it as a functor. The values on $\one$ and on $F(T_m)$ are those of Theorem~\ref{thm:abelian-equivalence}.
\end{proof}

\begin{remark}
Alternatively, Theorem~\ref{thm:tensor-equivalence} follows from \cite[Theorem 2.41]{BEO}, whose hypotheses on $\mathsf E$ (faithful, full on projectives in the sense that every morphism between projective objects is in the image and every projective object of the target is the image of a splitting object) are supplied by Propositions~\ref{prop:tensor-heart} and \ref{prop:E-faithful}. For $n=1$ the statement is classical: the semisimple heart $\cH_1$ is $\Ver_p$, as in \cite{GM94,AP95} and \cite[Section 2.2.5]{BFRSW}.
\end{remark}

\section{The Frobenius morphism and the inclusions $\Ver_{p^n}\subset\Ver_{p^{n+1}}$}\label{sec:frobenius}

This section identifies the inclusion $\sH$ of \cite[Theorem 4.34]{BEO} with the functor induced by pull-back along the Frobenius morphism and deduces Theorem B. Objects of the previous sections at level $n$ are now written $z_n$, $\chi_n$, $\cC_n$, $\cK_n$, $\cH_n$, $\Theta_n$; note $\chi_{n+1}=p\chi_n$, while $\delta$ does not depend on $n$.

\subsection{The Frobenius pull-back}

The Frobenius morphism of $G$ restricts to a surjective morphism $\pi\colon U_{n+1}\rtimes T\to U_n\rtimes T$, acting by $x\mapsto x^p$ on the unipotent group and $t\mapsto t^p$ on $T$. On distribution algebras it induces $D_{n+1}\to D_n$, $y_0\mapsto 0$ and $y_{j+1}\mapsto y_j$. The pull-back $\pi^*$ turns a $U_n\rtimes T$-module into a $U_{n+1}\rtimes T$-module on which $y_0$ acts as zero and $y_{j+1}$ acts as $y_j$ did, and multiplies all weights by $p$. It is exact and symmetric monoidal.

\begin{proposition}\label{prop:frobenius-functor}
Let $n\ge 1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The composite of $\pi^*$ with the functors to $\cC_{n+1}$ and $\cK_{n+1}$ sends graded free $D_n$-modules to zero and induces an exact symmetric monoidal functor $\cC_n\to\cK_{n+1}$.
\item This functor sends $z_n$ to $z_{n+1}$. Hence it annihilates $\cN_n$ and induces an exact symmetric monoidal functor $\Fr^*\colon\cK_n\to\cK_{n+1}$, with $\Fr^*(N(c))=(\Fr^*N)(c)$.
\item On $\Hom^\bullet_{\cK_n}(k,k)$ the functor $\Fr^*$ is the algebra homomorphism $\theta z_n^{-c}\mapsto\infl(\theta)z_{n+1}^{-c}$, where $\infl\colon H^\bullet(U_n,k)\to H^\bullet(U_{n+1},k)$ is pull-back along $\pi$.
\item $\Fr^*(L(i)|)\cong L(pi)|$. The functor $\Fr^*$ maps $\cH_n$ into $\cH_{n+1}$, and its restriction is an exact symmetric monoidal functor between these abelian categories.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $D_1=k[y_0]/(y_0^p)\subset D_{n+1}$, a normal Hopf subalgebra. Then $\pi^*(D_n\shift\nu)=(D_{n+1}\otimes_{D_1}k)\shift{p\nu}$, the module inflated from $U_{n+1}/U_1$. By the tensor identity \ref{I:lhs}, $(D_{n+1}\otimes_{D_1}k)\otimes Y\cong D_{n+1}\otimes_{D_1}(Y|_{D_1})$ naturally in the $D_{n+1}$-module $Y$. Apply this to the terms of the sequence $Z$ representing $z_{n+1}$. That sequence is inflated from $U_{n+1}/U_n$, and $U_1\subset U_n$ because $n\ge 1$; so restricted to $D_1$ it is a split exact sequence of graded vector spaces with trivial action, and its image under the exact functor $D_{n+1}\otimes_{D_1}(-)$ is split, as in the proof of Lemma~\ref{lem:induced}(a). Hence $z_{n+1}\cdot\id=0$ on $\pi^*(D_n\shift\nu)$, and this object is zero in $\cK_{n+1}$.

So the composite functor $\Phi$ from $U_n\rtimes T$-modules to $\cK_{n+1}$ annihilates graded free modules, hence every morphism that factors through one, and it factors through the additive quotient $\cC_n$. For a module $M$ choose a short exact sequence $0\to M\to I(M)\to\Sigma M\to 0$ with $I(M)$ graded free; its image is a triangle with zero middle term, which gives a natural isomorphism $\Phi(\Sigma M)\cong\Sigma\Phi(M)$ (two lifts of a map to the injective hulls differ by a map through a free module). Every distinguished triangle of $\cC_n$ is isomorphic to one coming from a short exact sequence $0\to M\to N\to L\to 0$ of modules, whose third morphism $\partial\colon L\to\Sigma M$ is obtained from the morphism of short exact sequences $(1,\ast,\partial)$ to $0\to M\to I(M)\to\Sigma M\to 0$. Applying the exact functor $\pi^*$ gives a morphism of short exact sequences of $U_{n+1}\rtimes T$-modules, and the naturality of connecting morphisms in $\cC_{n+1}$ shows that the connecting morphism of $\pi^*$ of the first sequence is the composite of $\pi^*(\partial)$ with the connecting morphism of $\pi^*$ of the second sequence, which is the isomorphism $\Phi(\Sigma M)\cong\Sigma\Phi(M)$ in $\cK_{n+1}$. So the induced functor $\cC_n\to\cK_{n+1}$ is exact. It is symmetric monoidal because $\pi^*$ is, with its coherence isomorphisms, the monoidal structures of $\cC_n$ and $\cK_{n+1}$ being induced from modules.

(b) The class $z_n$ is the class of the inflated periodic sequence of $B_{n-1}=\Dist(U_n/U_{n-1})$. The morphism $\pi$ maps $U_{n+1}/U_n$ isomorphically onto $U_n/U_{n-1}$ and sends $y_n$ to $y_{n-1}$, so $\pi^*$ of that sequence is the inflated periodic sequence of $B_n=\Dist(U_{n+1}/U_n)$ with weights multiplied by $p$, whose class is $z_{n+1}$. A functor induced from an exact functor of modules sends the Yoneda class of an exact sequence to the class of the image sequence; so $z_n\mapsto z_{n+1}$, which is invertible in $\cK_{n+1}$. If $z_n^m\cdot\id_a=0$, then on the image of $a$ the morphism $z_{n+1}^m\cdot\id$ is both zero and invertible, so the image is zero. By the universal property of the Verdier quotient the functor factors through $\cK_n$. The formula $\Fr^*(N(c))=(\Fr^*N)(c)$ holds because $\chi_{n+1}=p\chi_n$.

(c) For $d\ge 0$ a morphism $k\to\Sigma^dk_{-\mu}$ of $\cC_n$ is a Yoneda class, and the functor sends it to the class of the pulled-back sequence, which is the definition of inflation. By Proposition~\ref{prop:localised-hom} every element of $\Hom^\bullet_{\cK_n}(k,k)$ is $\theta z_n^{-c}$, and $\Fr^*$ is a functor with $\Fr^*(z_n)=z_{n+1}$.

(d) $\pi^*(L(i)|_{U_n\rtimes T})=L(i)^{(1)}|_{U_{n+1}\rtimes T}$, and $L(i)^{(1)}=L(pi)$ by \ref{I:steinberg}. The digits of $pi$ at level $n+1$ are $(0,i_0,\dots,i_{n-1})$, so the top digit of $pi$ is that of $i$, and $L(pi)|$ is a simple object of $\cH_{n+1}$ when $L(i)|$ is one of $\cH_n$. An exact functor of triangulated categories preserves extension closures, so $\Fr^*\cH_n\subset\cH_{n+1}$. Short exact sequences of a heart are the triangles in it, so the restriction is exact; the tensor products of the hearts are those of the ambient categories.
\end{proof}

\subsection{Recognition of the inclusion}

We recall from \ref{I:BEO} what is used about the inclusion $\sH$ of \cite[Theorem 4.34]{BEO}, in the indexing of this paper. For $n\ge 1$, $\sH\colon\Ver_{p^n}\to\Ver_{p^{n+1}}$ is a $k$-linear exact monoidal functor, hence faithful, constructed by extending the composite of $F$ with the Frobenius functor of \cite{EO} from $\cT_{n,p}$ to its abelian envelope. For $p^n>2$ the object $F(T_p)\in\Ver_{p^{n+1}}$ has length three with composition series $[F(T_{p-2}),\sU,F(T_{p-2})]$ for a simple object $\sU$, and $\sH(V)\cong \sU$, where $V=F(T_1)\in\Ver_{p^n}$. A Temperley--Lieb object of a monoidal category is an object $X$ with a left dual together with an isomorphism $\varphi\colon X\to X^*$ such that $\Tr((\varphi^{-1})^*\circ\varphi)=-2$; monoidal functors $\cT_p\to\cC$ correspond to Temperley--Lieb objects of $\cC$ by evaluation at $T_1$.

\begin{proposition}\label{prop:recognise-H}
Let $p^n>2$. The functor $\sH'=\Theta_{n+1}^{-1}\circ\Fr^*\circ\Theta_n\colon\Ver_{p^n}\to\Ver_{p^{n+1}}$ is isomorphic to $\sH$ as a $k$-linear functor, and $\sH\circ F\cong\sH'\circ F$ as monoidal functors on $\cT_{n,p}$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:frobenius-functor}(d) and Theorem~\ref{thm:tensor-equivalence}, $\sH'$ is a $k$-linear exact symmetric monoidal functor between tensor categories, hence a faithful symmetric tensor functor.

\emph{Step 1: $\sH'(V)\cong \sU$.} The modules $T_1$, $T_{p-2}$ and $T_p$ lie outside the window $[p^{n-1}-1,p^n-2]$ when $n\ge 2$, so we use the isomorphism $\Theta\circ F\cong\mathsf E$ of Theorem~\ref{thm:tensor-equivalence} rather than Theorem~\ref{thm:abelian-equivalence}: it gives $\Theta_n(V)=\Theta_n(F(T_1))\cong\mathsf E(T_1)=L(1)|$ (note $T_1\notin\cI_n$ since $p^n>2$), and at level $n+1$ it gives $\Theta_{n+1}(F(T_p))\cong T_p|$ and $\Theta_{n+1}(F(T_{p-2}))\cong L(p-2)|$. Also $\Fr^*(L(1)|)=L(p)|$ by Proposition~\ref{prop:frobenius-functor}(d). The $G$-module $T_p$ has composition factors $L(p-2)$, $L(p)$, $L(p-2)$: its character is $\chi(p)+\chi(p-2)$ by \ref{I:tilting}, and $\chi(p)-\chi(p-2)=e^p+e^{-p}$ is the character of $L(p)=L(1)^{(1)}$. All weights of $T_p$ have absolute value at most $p<p^{n+1}-1$, and $L(p)$, $L(p-2)$ are simple objects of $\cH_{n+1}$, because the top digit of $p$ at level $n+1$ is at most $p-2$ unless $p=2$ and $n=1$, which is excluded. So in $\cH_{n+1}$ the object $T_p|$ has composition factors $L(p-2)|,L(p)|,L(p-2)|$, while by \cite[Lemma 4.30]{BEO} those of $F(T_p)$ are $F(T_{p-2}),\sU,F(T_{p-2})$. The objects $L(p)|$ and $L(p-2)|$ are distinct simple objects of $\cH_{n+1}$ (Lemma~\ref{lem:smc}). Comparing the multisets of composition factors of $\Theta_{n+1}(F(T_p))\cong T_p|$, namely $\{\Theta_{n+1}(F(T_{p-2})),\Theta_{n+1}(\sU),\Theta_{n+1}(F(T_{p-2}))\}=\{L(p-2)|,L(p)|,L(p-2)|\}$ with $\Theta_{n+1}(F(T_{p-2}))\cong L(p-2)|$, the Jordan--Hölder theorem gives $\Theta_{n+1}(\sU)\cong L(p)|$. Hence $\sH'(V)\cong\Theta_{n+1}^{-1}(L(p)|)\cong \sU\cong \sH(V)$.

\emph{Step 2.} Compose $\sH$ and $\sH'$ with $F\colon\cT_p\to\Ver_{p^n}$. This gives two monoidal functors $\cT_p\to\Ver_{p^{n+1}}$, each determined up to monoidal isomorphism by its value on $T_1$ as a Temperley--Lieb object $(X,\varphi)$. Both have $X\cong \sU$; fix such isomorphisms. Since $\sU$ is simple and self-dual, $\Hom(\sU,\sU^*)$ is a line and the two isomorphisms $\varphi,\varphi'$ differ by a scalar $\lambda\in k^\times$. The trace condition does not see the scalar, and multiplication on $\sU$ by a square root of $\lambda^{\pm1}$ is an isomorphism between the two Temperley--Lieb objects. So $\sH\circ F\cong \sH'\circ F$ as monoidal functors on $\cT_p$. Since $\cT_p\to\cT_{n,p}$ is full and bijective on objects, this is a monoidal isomorphism of functors on $\cT_{n,p}$.

\emph{Step 3.} Let $A=\End_{\Ver_{p^n}}(F(Q))$, so that $\Ver_{p^n}$ is equivalent to the category of finite-dimensional right $A$-modules with $F(Q)$ corresponding to $A$, and the full subcategory $\mathrm{add}\,F(Q)$ of finite direct sums of summands of $F(Q)$ is the category of projective objects. Since $F$ is fully faithful, Step~2 gives a natural isomorphism $\eta$ between the restrictions of $\sH$ and $\sH'$ to $\mathrm{add}\,F(Q)$. Both $\sH$ and $\sH'$ are exact, in particular right exact and additive. For an object $X$ of $\Ver_{p^n}$ choose a presentation $P_1\xrightarrow{\ a\ }P_0\to X\to 0$ with $P_0,P_1\in\mathrm{add}\,F(Q)$; then $\sH(X)=\operatorname{coker}\sH(a)$ and $\sH'(X)=\operatorname{coker}\sH'(a)$, and $\eta_{P_0}$, $\eta_{P_1}$ induce an isomorphism $\eta_X\colon\sH(X)\to\sH'(X)$ on the cokernels. It is independent of the presentation and natural in $X$: a morphism $X\to X'$ lifts to a morphism of presentations, uniquely up to homotopy, since the $P_i$ are projective, and $\eta$ is natural on $\mathrm{add}\,F(Q)$. Hence $\sH\cong\sH'$ as $k$-linear functors.
\end{proof}

\begin{remark}
For $p^n=2$, $\Ver_2$ is the category of vector spaces, and every $k$-linear tensor functor out of it is isomorphic to the unit functor; so $\sH'\cong \sH$ in this case as well. That the inclusion $\Ver_{p^n}\subset\Ver_{p^{n+1}}$ is induced by the Frobenius twist of representations is also shown, in a different model, in \cite[Section 4]{N}.
\end{remark}

\begin{remark}
The functor $\sH'$ is symmetric monoidal, and Proposition~\ref{prop:recognise-H} gives $\sH\circ F\cong\sH'\circ F$ as monoidal functors, with both sides faithful. If one grants the universal property of the abelian envelope for multitensor categories without a braiding, which \cite[proof of Theorem 2.42(ii)]{BEO} assert with reference to \cite[Theorem 9.2.1]{EHS}, it follows that $\sH\cong\sH'$ as monoidal functors, hence that the inclusion $\sH$ of \cite[Theorem 4.34]{BEO} is symmetric. The same conclusion follows from the symmetry of the Frobenius functor of \cite{EO}. Neither statement is used below: Proposition~\ref{prop:map-on-rings} needs only an isomorphism of $k$-linear functors.
\end{remark}

\subsection{The map on the rings}

\begin{proposition}\label{prop:map-on-rings}
Under the isomorphisms of Corollary~\textup{\ref{cor:ext-hom}} at the levels $n$ and $n+1$, the map induced by $\sH$ on $\Ext^\bullet(\one,\one)$ is $\theta z_n^{-c}\mapsto\infl(\theta)z_{n+1}^{-c}$.
\end{proposition}

\begin{proof}
Isomorphic functors induce the same map on $\Ext^\bullet(\one,\one)$: a natural isomorphism $\eta\colon \sH'\Rightarrow \sH$ applied to the terms of a Yoneda extension of $\one$ by $\one$ gives an isomorphism of the two image extensions which on both ends is $\eta_\one$; after identifying $\sH(\one)$ and $\sH'(\one)$ with $\one$, $\eta_\one$ is a nonzero scalar, and conjugation by a scalar is the identity on Yoneda classes. The map induced by $\sH'$ corresponds under $\Theta_n$, $\Theta_{n+1}$ to the map induced by $\Fr^*$ on Yoneda extensions in the hearts, which by Lemma~\ref{lem:heart-ext}(f) is the map induced by $\Fr^*$ on $\Hom^\bullet_{\cK}(k,k)$. Apply Proposition~\ref{prop:frobenius-functor}(c).
\end{proof}

As algebras $D_{n+1}=B_0\otimes D_{n+1}/(y_0)$, and $\pi$ identifies $D_{n+1}/(y_0)$ with $D_n$. By the Künneth formula, inflation is the inclusion of the second tensor factor in $H^\bullet(U_{n+1},k)=H^\bullet(B_0,k)\otimes H^\bullet(U_n,k)$; it is injective and multiplies weights by $p$. Fix generators $\lambda,x$ of $H^\bullet(k[y]/(y^p),k)$ once and for all, and let $\lambda_j,x'_j$ at every level be their images under the identification $B_{j-1}\cong k[y]/(y^p)$, $y_{j-1}\mapsto y$. Since $\pi$ sends $y_j$ to $y_{j-1}$, these identifications are compatible with $\pi$, and
\[
\infl(x'_j)=x'_{j+1},\qquad\infl(\lambda_j)=\lambda_{j+1},\qquad\infl(z_n)=z_{n+1}.
\]

\begin{theorem}\label{thm:B}
With the generators just fixed, the isomorphisms $\Ext^\bullet_{\Ver_{p^n}}(\one,\one)\cong E_{n-1}(p)$ of Theorem~\textup{\ref{thm:A}} carry the map induced by the inclusion $\sH\colon\Ver_{p^n}\to\Ver_{p^{n+1}}$ to the homomorphism $E_{n-1}(p)\to E_n(p)$ sending $x_i\mapsto x_i$ and $\xi_i\mapsto\xi_i$, that is, to the restriction to integer degrees of the inclusion $R(n-1,p)\subset R(n,p)$. In particular the induced map is injective.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:naming} names $x_i=x'_{n-i}$ and $\xi_i=\lambda_{n+1-i}$ at level $n$, and $x_i=x'_{n+1-i}$ and $\xi_i=\lambda_{n+2-i}$ at level $n+1$ (respectively $x_i=\lambda_{n-i}$ and $x_i=\lambda_{n+1-i}$ for $p=2$). Inflation raises every index by one. So by Proposition~\ref{prop:map-on-rings}, which applies for $p^n>2$ by Proposition~\ref{prop:recognise-H} and for $p^n=2$ by the remark following it, the induced map sends $x_i$ to $x_i$ and $\xi_i$ to $\xi_i$ for $1\le i\le n-1$; the generators $x_n$ and $\xi_n$ of $E_n(p)$ are new. This map is the restriction to integer degrees of the inclusion $R(n-1,p)\subset R(n,p)$, and in particular it is injective.
\end{proof}

Theorems~\ref{thm:A} and \ref{thm:B} together are Conjecture~\ref{conj}.

\appendix

\section{Proof of Lemma~\ref{lem:smc}}\label{app:smc}

For classes $\mathcal X,\mathcal Y$ of objects let $\mathcal X*\mathcal Y$ be the class of objects $Z$ admitting a triangle $X\to Z\to Y\to X[1]$ with $X\in\mathcal X$ and $Y\in\mathcal Y$. The operation $*$ is associative, by the octahedral axiom. An object lies in $\filt(\mathcal X)$ if and only if it is zero or lies in $\{X_1\}*\cdots*\{X_t\}$ for some $X_1,\dots,X_t\in\mathcal X$.

\emph{Triangulated subcategory.} $\cD$ is closed under shifts, and the cone of $f\colon X\to Y$ lies in $\{Y\}*\{X[1]\}$; so $\cD$ is a triangulated subcategory.

\emph{Orthogonality.} $\Hom(S_i[m],S_j[m'])=\Hom(S_i,S_j[m'-m])=0$ for $m\ge 0>m'$. By long exact sequences, $\Hom(X,Y)=0$ for $X\in\cD^{\le 0}$ and $Y\in\cD^{\ge 1}:=\cD^{\ge 0}[-1]=\filt\{S_i[m]:m\le-1\}$. Also $\cD^{\le 0}[1]\subset\cD^{\le 0}$ and $\cD^{\ge 0}[-1]\subset\cD^{\ge 0}$.

\emph{Sorting.} Let $a<b$ and $Z\in\{S_i[a]\}*\{S_j[b]\}$. Then $Z=0$ or $Z\in\{S_j[b]\}*\{S_i[a]\}$. Indeed, the triangle $S_i[a]\to Z\to S_j[b]\xrightarrow{h}S_i[a+1]$ has $h\in\Hom(S_j,S_i[a+1-b])$. If $a+1<b$ this group is zero. If $a+1=b$ it is $\Hom(S_j,S_i)$, so either $h=0$, or $i=j$ and $h$ is an isomorphism, because $\End(S_i)$ is a division ring. If $h=0$ the triangle splits, $Z\cong S_i[a]\oplus S_j[b]$, and a direct sum lies in the product taken in either order. If $h$ is an isomorphism, $Z=0$.

\emph{Decomposition.} Let $0\ne X\in\cD$, say $X\in\{S_{i_1}[m_1]\}*\cdots*\{S_{i_t}[m_t]\}$. By associativity, the sorting step may be applied to any two neighbours with $m_l<m_{l+1}$: it either exchanges them or, if their product is zero, removes both, since $\{0\}*\mathcal Y=\mathcal Y$ up to isomorphism. Each step lowers the number of pairs $l<l'$ with $m_l<m_{l'}$ or the length $t$, so after finitely many steps either $X=0$ or $X\in\{S[m'_1]\}*\cdots*\{S[m'_s]\}$ with $m'_1\ge\cdots\ge m'_s$. Cutting this sequence between the shifts $\ge 0$ and the shifts $\le-1$ gives a triangle $X'\to X\to X''$ with $X'\in\cD^{\le 0}$ and $X''\in\cD^{\ge 1}$. Together with orthogonality this is a $t$-structure on $\cD$; it is bounded because the sequences are finite.

\emph{The heart.} Clearly $\filt\{S_i\}\subset\cD^{\le 0}\cap\cD^{\ge 0}$. Conversely let $X$ be in the heart. As an object of $\cD^{\le 0}$ it has, by the sorting above, a triangle $X'\to X\to X''$ with $X'\in\filt\{S_i[m]:m\ge 1\}=\cD^{\le-1}$ and $X''\in\filt\{S_i\}$. Since $X\in\cD^{\ge 0}$, the map $X'\to X$ is zero by orthogonality; so $X''\cong X\oplus X'[1]$. The inclusion of $X'[1]\in\cD^{\le-2}$ into $X''\in\cD^{\ge 0}$ is zero by orthogonality, so the identity of $X'[1]$ is zero and $X'=0$. Hence $X\cong X''\in\filt\{S_i\}$.

\emph{Abelian, of finite length.} The heart of a $t$-structure is abelian, and its short exact sequences are the triangles with three terms in it \ref{I:textbook}. So every nonzero $X\in\cH$, being in $\{S_{i_1}\}*\cdots*\{S_{i_t}\}$, has a finite filtration in $\cH$ with quotients among the $S_i$, and has some $S_j$ as a subobject. Each $S_i$ is simple: if $0\ne A\subset S_i$ in $\cH$, take $S_j\subset A$; the composite $S_j\to A\to S_i$ is a monomorphism, so it is nonzero, so $j=i$ and it is an isomorphism; then $A\to S_i$ is a monomorphism with a right inverse, hence an isomorphism. So the $S_i$ are the simple objects, pairwise non-isomorphic since $\Hom(S_i,S_j)=0$ for $i\ne j$, and every object has finite length. \qed

\section{Inverting a morphism to an invertible object}\label{app:invert}

Let $(\cK,\otimes,\one)$ be a symmetric tensor triangulated category, so that $\End(\one)$ acts centrally on all morphism groups, let $u$ be an invertible object and $z\colon\one\to u$ a morphism. Write $u^c=u^{\otimes c}$ and $z^c_Y=z^{\otimes c}\otimes Y\colon Y\to u^c\otimes Y$. Let $C=\cone(z)$, let $\cN$ be the thick tensor ideal generated by $C$, and let $\mathsf q\colon\cK\to\cK/\cN$ be the Verdier quotient. We use three standard facts: (V1) $\cK/\cN$ is tensor triangulated and $\mathsf q$ is exact and monoidal; (V2) every morphism $X\to Y$ of $\cK/\cN$ is a fraction $\mathsf q(s)^{-1}\mathsf q(a)$ with $a\colon X\to Y'$, $s\colon Y\to Y'$ and $\cone(s)\in\cN$; (V3) $\mathsf q(f)=0$ if and only if $f$ factors through an object of $\cN$.

\begin{lemma}\label{lem:invert}
For all $X,Y$ the map
\[
\varinjlim_c\Hom_\cK(X,u^c\otimes Y)\longrightarrow\Hom_{\cK/\cN}(X,Y),\qquad[f]\mapsto\mathsf q(z^c_Y)^{-1}\mathsf q(f),
\]
with transition maps $f\mapsto(z\otimes u^c\otimes Y)\circ f$, is well defined and bijective, and it carries $[g]\circ[f]:=[(u^c\otimes g)\circ f]$ to composition. Moreover:
\begin{enumerate}[label=\textup{(L\arabic*)}]
\item $z\otimes z\otimes C=0$;
\item the objects $a$ with $z^m_a=0$ for some $m\ge 1$ form a thick tensor ideal, equal to $\cN$;
\item if $\cone(s)\in\cN$ for $s\colon Y\to Y'$, then $v\circ s=z^m_Y$ for some $m$ and some $v\colon Y'\to u^m\otimes Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
The symmetry of $u\otimes u$ is multiplication by a scalar $\varepsilon$ with $\varepsilon^2=1$, and $z\otimes u=\varepsilon\,(u\otimes z)$.

(L1) In the triangle $\one\xrightarrow{z}u\xrightarrow{g}C\xrightarrow{h}\Sigma\one$ one has $(z\otimes C)\circ g=z\otimes g=(u\otimes g)(z\otimes u)=\varepsilon\,u\otimes(gz)=0$, so $z\otimes C=a\circ h$ for some $a$; and $(u\otimes h)\circ(z\otimes C)=z\otimes h=\pm(z\otimes\Sigma\one)\circ h=0$, so $z\otimes C=(u\otimes g)\circ b$ for some $b$. Hence $z\otimes z\otimes C=(u\otimes(ah))\circ(u\otimes g)\circ b=0$.

(L2) In a triangle $a\xrightarrow{i}b\to c$ with $z^m_a=0$ and $z^l_c=0$ one gets $z^l_b=(u^l\otimes i)\circ w$ for some $w$, and then $z^{m+l}_b=0$ by naturality; so the class is closed under extensions, and clearly under shifts, summands and tensoring with arbitrary objects. It contains $C$ by (L1), so $\cN$ is contained in it; conversely if $z^m_a=0$ then $a$ is a direct summand of $\Sigma^{-1}\cone(z^m)\otimes a\in\cN$.

(L3) Let $\kappa\colon\Sigma^{-1}\cone(s)\to Y$ be the map of the triangle of $s$. Then $z^m_Y\circ\kappa=(u^m\otimes\kappa)\circ z^m_{\Sigma^{-1}\cone(s)}=0$ for $m$ large by (L2), so $z^m_Y$ factors through $s$.

Each $\mathsf q(z^c_Y)$ is invertible since $\cone(z_Y)=C\otimes Y\in\cN$; so the map is well defined. Surjectivity: by (V2) and (L3), $\mathsf q(s)^{-1}\mathsf q(a)=\mathsf q(z^m_Y)^{-1}\mathsf q(va)$. Injectivity: if $\mathsf q(f)=0$ then by (V3) $f$ factors through some $a\in\cN$, and $z^m_a=0$ gives $(z^m\otimes u^c\otimes Y)\circ f=0$. Composition: by naturality $(u^c\otimes g)\circ z^c_Y=(z^c\otimes u^d\otimes W)\circ g$.
\end{proof}

The steps (L1) to (L3) are those of Sanders \cite[Lemmas 3.3, 7.5, 7.6]{S}, written there for an endomorphism of the unit; the construction goes back to Balmer \cite{Ba}. Proposition~\ref{prop:localised-hom} is Lemma~\ref{lem:invert} for $\cK=\cC_n$ and $u=k(1)$: there $\Hom_{\cC_n}(M,\Sigma^dN(c))$ is the weight-$c\chi$ part of $\widehat{\Ext}^{\,d+\delta c}_{U_n}(M,N)$ and the composition of the lemma is the Yoneda product.

\subsection*{Note on the origin of the argument}

The original argument of this paper was found by Claude. The present text, from Section~1 on, is a rewriting of that argument, also by Claude. The authors of the section ``Introduction to the AI proof'' are D.~Benson and P.~Etingof.

\end{document}